\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.78in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{xcolor}
\usepackage{pict2e}
\IfFileExists{microtype.sty}{\usepackage[expansion=false]{microtype}}{}
\definecolor{navy}{gray}{0}
\definecolor{teal}{gray}{.04}
\definecolor{rust}{gray}{.5}
\definecolor{grid}{gray}{.8}
\usepackage[unicode,pdfencoding=auto,bookmarksnumbered,
 colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=teal]{hyperref}
\hypersetup{pdfauthor={Kevin Cui},pdflang={en-US},pdfdisplaydoctitle=true}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\E}{\mathbb E}

\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\TC}{\operatorname{TC}}
\newcommand{\cL}{\mathcal L}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\dd}{\mathrm d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\one}{\mathbf 1}
\newcommand{\cR}{\mathcal R}
\newcommand{\matP}{\mathcal P}
\newcommand{\matQ}{\mathcal Q}
\newcommand{\code}[1]{\texttt{#1.py}}

\hypersetup{pdftitle={The Cost of Gaussianity in Networks of Independent Sources},
 pdfsubject={Preprint. R\'enyi approximation, Gaussian proposals and source constraints}}
\title[The cost of Gaussianity]{The Cost of Gaussianity in Networks\\of Independent Sources}
\author{Kevin Cui}
\date{December 28, 2026}
\begin{document}
\begin{abstract}
Can Gaussian proposals efficiently approximate a Gaussian target
when different terminals observe different independent sources?
We exhibit networks in which restricting proposals to be jointly
Gaussian increases the minimum forward R\'enyi divergence by an
arbitrarily large factor, even when the proposals may jointly
generate arbitrarily many independent copies of the target.
Each target pair is correlated, but its two terminals use
complementary sources. As the correlations approach one at
different speeds, we characterize the Gaussian cost by a weighted
partition of the cut incidence vectors into independent sets.
The additive error per copy is bounded uniformly in the
correlations, the copy count and every positive divergence order.
The lower bound uses a determinant expansion that charges each
record for the precision missing from its assigned direction.
General proposals can divide records into digits. When our
two fractional bounds agree, the largest ratio of leading
costs is asymptotic to the natural logarithm of the number
of pairs, uniformly over copy counts at each fixed order.
For three sources a ratio of five to four persists after
pooling, although pooling removes the leading penalty at equal
speeds. We also prove strict Gaussian suboptimality at fixed
correlations for the three singleton cuts from relative entropy
through maximum divergence whenever two correlations are nonzero.
At maximum divergence the proof extends to any number of distinct
singleton cuts on at least three sources.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Consider three independent sources and six outputs,
\begin{equation}
   U_i=f_i(L_i),\qquad V_i=g_i(L_{-i}),\qquad i=1,2,3.
   \label{eq:network}
\end{equation}
Here \(L_{-i}\) consists of the two sources other than \(L_i\).
The target is a product of three correlated Gaussian pairs.
Every feasible proposal has independent outputs within a pair.
A proposal can, however, couple the errors across pairs because
different terminals observe some of the same sources.
How much does it cost to require the proposal itself to be
jointly Gaussian?

For correlation \(\rho_i\), define the precision
\(\ell_i=\ln(1/\sqrt{1-\rho_i})\). Let each terminal use a
single map for \(n\) copies. Only the target has to factor
across copies. At precisions \((2L,L,L)\), the minimum
order-two divergence per copy is
\begin{equation}
\begin{aligned}
       2L+O(1)&\quad\text{over all proposals},\\
       (2+\ceil{n/2}/n)L+O(1)&\quad\text{over Gaussian proposals}.
\end{aligned}\label{eq:lead}
\end{equation}
The errors are bounded independently of \(L,n\). Even
with unlimited pooling the leading Gaussian cost is
\(25\%\) higher. At equal precisions, two copies erase the
leading penalty. Corollary~\ref{cor:finite} gives a finite
example. Section~\ref{sec:pool} constructs networks on which
any prescribed factor is exceeded for every copy count at
sufficiently high precision.

A linear realization may mix every available input and
copy. A determinant expansion nevertheless assigns whole
records to independent sets of incidence rows. General proposals can distribute different digits of one
record among several such sets. The distinction survives
fractional averaging of the Gaussian assignments.

At common correlation \(1/2\) in \eqref{eq:network}, a rule
using three exponential clocks reduces the optimal Gaussian
second moment by more than \(12.03\%\). We prove strict
improvement more generally by local perturbations. At
maximum divergence these must improve the density ratio
on a whole unbounded subspace.

\subsection{Model}
For \(m\ge2\) let \([m]=\{1,\ldots,m\}\). A list of
\(K\) cuts consists of nonempty proper subsets \(A_i\) of
\([m]\) paired with their complements. Repetitions are
permitted. A proposal law belongs to \(\cL\) if its
outputs are measurable functions of independent random
elements \(L_1,\ldots,L_m\) of standard Borel spaces with
\begin{equation}
   U_i=f_i(L_{A_i}),\qquad V_i=g_i(L_{A_i^c}) .
 \label{eq:local}
\end{equation}
Each source may include additional independent variables,
including private randomness for any terminal observing it.
The subclass \(\cL_{\rm G}\) has jointly Gaussian outputs.
Let \(\cR\) be the larger class of all Gaussian output laws
satisfying only \(\Cov(U_i,V_i)=0\).

The target \(G\) consists of independent centered Gaussian
pairs of unit marginal variances and correlations
\(|\rho_i|<1\). We may change signs to make all \(\rho_i\)
nonnegative. A pair is active if \(\rho_i>0\).
Use natural logarithms and forward R\'enyi divergences
\cite{vEH}. For \(0<\gamma<\infty,\ \gamma\ne1\), put
\(\beta=\gamma-1\) and
\begin{align}
  \mathcal J_\gamma(P)&=\int g^\gamma p^{1-\gamma}\,\dd\mu,
       \qquad D_\gamma(G\Vert P)=\frac{\ln\mathcal J_\gamma(P)}{\beta},
 \label{eq:obj}
\end{align}
with densities relative to a common dominating measure.
Use relative entropy at one and log essential supremum
of \(\dd G/\dd P\) at infinity. Failure of \(G\ll P\)
gives infinite divergence for orders at least one. Below
one disjoint supports in the measure-theoretic sense give
infinite divergence. Denote the three infima by
\[
 B_\gamma=\inf_{\cL}D_\gamma,\qquad
 B_\gamma^{\rm G}=\inf_{\cL_{\rm G}}D_\gamma,\qquad
 B_\gamma^{\rm R}=\inf_{\cR}D_\gamma.
\]

\subsection{A weighted partition law}
For the rate results orient each cut to omit source \(m\)
on its first side. Let \(a_i\in\{0,1\}^m\) be its incidence
row. For \(F\subseteq[K]\) write \(d(F)\) for the real
rank of the corresponding rows and \(b(F)\) for the number
of distinct columns minus one, counting the all-zero column.
Set \(d(\emptyset)=b(\emptyset)=0\). Then
\(1\le d(F)\le b(F)\) for nonempty \(F\).

Let \(B_{\gamma,n}\) and \(B^{\rm G}_{\gamma,n}\) denote
the respective infima for \(G^{\otimes n}\) with the entire
list of cuts repeated \(n\) times on the same sources.
The \(n\) functions corresponding to one terminal are
equivalent to a single vector-valued function. All rates
below apply to this unrestricted block model.
Put
\[
 t=t_\gamma=
 \begin{cases}
     \gamma/(1-\gamma),&0<\gamma<1/2,\\
     1,&1/2\le\gamma\le\infty .
 \end{cases}
\]
A batch \(J\) is a nonempty independent set of incidence
rows. Its cost at precisions \(\ell=(\ell_i)_i\) is
\begin{align}
 c_t(J)&=\min_{u\ge0}\Big\{u+t\sum_{i\in J}(\ell_i-u)_+\Big\}
                  \notag\\
       &=\int_0^\infty\min\{1,t|\{i\in J:\ell_i>x\}|\}\,\dd x .
 \label{eq:batch}
\end{align}
The second identity follows by integrating the two terms
on either side of the minimizing threshold. Equivalently,
sort the precisions in decreasing order and charge \(t\)
per entry until the total weight reaches one, splitting
the last weight if necessary. At \(t=1\) the cost is just
the largest precision in the batch.
Define
\begin{equation}
 \mathsf G_{n,t}(\ell)=
    \min_{\mathcal P}\sum_{J\in\mathcal P}c_t(J),
 \label{eq:gpart}
\end{equation}
where \(\mathcal P\) partitions all \(nK\) labeled rows
into batches. Parallel copies cannot occur in one batch.

For a vector \(u\ge0\) let \(u(F)=\sum_{i\in F}u_i\).
For \(a=d,b\), define the fractional costs
\begin{align}
 R_a(u)&=\max_{F\ne\emptyset}\frac{u(F)}{a(F)},\notag\\
 F_a(\ell,t)&=\min_{0\le u\le\ell}
       \Big\{R_a(u)+t\sum_i(\ell_i-u_i)\Big\}.
 \label{eq:LP}
\end{align}
At \(t=1\) this equals \(R_a(\ell)\) by the
\(\ell_1\)-Lipschitz bound on \(R_a\).
All three costs are homogeneous in \(\ell\).

\begin{theorem}[Uniform weighted costs]\label{th:rates}
For any fixed list of cuts there is a constant \(C\)
depending only on the list such that for all \(n\ge1\),
\(0<\gamma\le\infty\) and \(0\le\rho_i<1\),
\begin{align}
 \left|\frac{B^{\rm G}_{\gamma,n}}n-
           \frac{\mathsf G_{n,t}(\ell)}n\right|&\le C,
                                           \label{eq:ginteger}\\
 F_b(\ell,t)-C\ \le\ \frac{B_{\gamma,n}}n
                      &\le F_d(\ell,t)+C .\label{eq:fullcost}
\end{align}
Here \(\ell_i=\ln(1/\sqrt{1-\rho_i})\).
\end{theorem}
The copy count can grow arbitrarily fast with the
precisions. The fractional bounds agree in the examples
of Section~\ref{sec:pool}. Proposition~\ref{prop:chi} gives
a variational rate for general lists.

\begin{theorem}[A penalty that survives pooling]\label{th:unbounded}
Fix \(0<\gamma_0\le\infty\) and \(A>1\).
There exist a finite list of distinct cuts, a vector
\(v\) of positive relative precisions and \(L_0<\infty\) such that
for \(\ell=Lv,\ L\ge L_0\),
\begin{equation}
     B^{\rm G}_{\gamma_0,n}> A B_{\infty,n}
                           \qquad\text{for every }n\ge1 .
 \label{eq:unbounded}
\end{equation}
More precisely, fix \(0<t_0\le1\). For lists of \(K\)
distinct cuts and \(v>0\) normalized by
\(F_b(v,t)=F_d(v,t)=1\),
\begin{equation}
      \sup_{\text{lists},\,v}\mathsf G_{n,t}(v)/n
           =(1+o(1))\ln K\quad (K\to\infty),
 \label{eq:sharp}
\end{equation}
uniformly over \(n\ge1\) and \(t_0\le t\le1\).
The same law holds if the copy limit is taken first.
\end{theorem}
Thus the comparison holds also at every common order
\(\gamma\ge\gamma_0\) by monotonicity. In \eqref{eq:sharp}
take the high-precision coefficients at fixed network size
before increasing \(K\). At order two, a divergence gap per
copy gives an exponential factor in the second moment.

\subsection{Strict improvement at fixed correlations}
For source \(j\) let \(\sigma_i(j)=1\) on \(A_i\) and
\(-1\) otherwise. Call a design balanced if some probability
weights on the sources satisfy
\begin{equation}
 \sum_j\omega_j\sigma_i(j)=0,\qquad
 \sum_j\omega_j\sigma_i(j)\sigma_k(j)=0\quad(i\ne k).
 \label{eq:balance}
\end{equation}
The side indicators at a source drawn according to the
weights are fair and pairwise independent. This imposes
no dependence among the generating sources.

\begin{theorem}[Strict Gaussian loss]\label{th:strict}
In each of the following cases,
\begin{equation}
 B_\gamma<B_\gamma^{\rm G}
 \quad\Longleftrightarrow\quad
        \#\{i:\rho_i\ne0\}\ge2 .
 \label{eq:strict}
\end{equation}
\begin{enumerate}
\item For the three singleton cuts \eqref{eq:network},
      \(1\le\gamma\le\infty\).
\item For any list of distinct singleton cuts on \(m\ge3\)
      sources, \(\gamma=\infty\). If at least one source is
      outside the active singleton indices, this holds for
      all \(0<\gamma\le\infty\).
\item For a balanced design, \(0<\gamma\le\infty\).
      In this case \(B_\gamma^{\rm G}=B_\gamma^{\rm R}\).
\end{enumerate}
In the strict cases at finite order a Gaussian minimizer
admits a realization improved by a single Bernoulli switch
at one source. Conditional on either value the law is Gaussian.
\end{theorem}

The distinction between the first and third cases matters.
The three singleton cuts leave one intersection empty
between each two cuts. The three cuts \(12\mid34,13\mid24,
14\mid23\) on four sources are balanced with uniform weights.
More generally take \(2^a\) sources indexed by binary vectors
of length \(a\). Any list of distinct nonzero binary linear
forms gives a balanced design.

\subsection{Context and organization}
When \(G\ll P\), write \(W=\dd G/\dd P\). The largest
second moment of \(W f\) under \(P\) over \(|f|\le1\) is
\(\mathcal J_2(P)\), attained by \(f=1\). The variance
of \(W\) is \(\mathcal J_2(P)-1\). Importance sampling
therefore motivates the order-two calculation \cite{IS}.
At order infinity \(e^{D_\infty}\) is the minimum mean
number of proposals in exact rejection sampling with a
central test. Indeed an accepted law with mean cost \(c\)
is dominated by \(cP\), and acceptance with probability
\(W/c\) attains this bound for \(c=\|W\|_\infty\).
We count proposals and make no runtime claim.

The single-pair problem is related to minimization over product
laws \cite{LP}. Gaussian H\"older inequalities \cite{CDP}
handle the lower orders in that benchmark. In a network
even joint Gaussianity leaves constraints beyond the missing
within-pair covariances. The semidefinite decomposition of
Kela et al.\ \cite{Kela} gives the precise classical cone.
For a broader covariance obstruction under a restriction on
network topology, see Beigi and Renou \cite{BR}.
The relaxation to within-pair zeros
at relative entropy is the population version of covariance
estimation with specified zeros \cite{CDR}. Edmonds' partition
criterion \cite{Ed} governs the independent batches. At
\(t=1\), the sum of the maximum weights over parts is
a known matroid partition objective \cite{KKMS}. Our question
is why this combinatorial cost controls \emph{arbitrary}
Gaussian factorizations, even when all copies can be mixed.
The determinant argument in Lemma~\ref{lem:det} supplies
that connection and gives the lower orders as well.

A companion preprint \cite{priorB} studies the incidence rank
and entropy bounds at high orders for equal-rate lists.
The present article develops the weighted partition law
across all orders and copy counts, the unbounded loss under
pooling, the fixed-correlation switch and maximum-divergence
proofs, and the order-two numerical certificates. All proofs
are included.

\section{Gaussian covariances and their costs}\label{sec:relax}

Let \(T\) be the target covariance, \(S\) a competitor
covariance, and \(X=T^{-1/2} S T^{-1/2}\).
A singular Gaussian law has infinite divergence at every
positive order since the target has a density. For centered
nonsingular laws Gaussian integration gives
\begin{equation}\label{eq:spectral}
 2D_\gamma=\tr f(X).
 \end{equation}
 With \(\beta=\gamma-1\) at every finite order,
 \begin{equation*}
 f(x)=
 \begin{cases}
    x^{-1}-1+\ln x,&\gamma=1,\\
    (\gamma\ln x-\ln(\gamma x-\beta))/\beta,&\gamma\ne1,\infty,\\
    \ln x,&\gamma=\infty.
 \end{cases}
\end{equation*}
The domains are \(x>0\), \(x>\max(0,\beta/\gamma)\), and \(x\ge1\),
respectively. Indeed whitening the target and diagonalizing
\(X\) gives scalar likelihood ratios, and completing the
square shows that a nonzero mean strictly increases a
finite value, or makes it infinite. At infinity one can
also evaluate the ratio at the target mean to see the
strict increase. All scalar costs are nonnegative and
sublevel sets are compact in their domains.

\subsection{Covariances generated by the sources}
A feasible Gaussian covariance is exactly a sum of positive
semidefinite matrices, one per source, each supported on
the coordinates using that source. This is the covariance decomposition of
\cite{Kela}. To verify it, decompose a centered output vector \(Z\)
into the mutually orthogonal components
\[
 \sum_{C\subseteq D}(-1)^{|D|-|C|}
                    \E[Z\mid L_C],\qquad
                         \emptyset\ne D\subseteq[m].
\]
Independence makes different components orthogonal by
integrating in a source of their symmetric difference.
Each component is supported on coordinates that can see
all sources in \(D\). Assign its covariance to any source
in \(D\). Conversely independent Gaussian vectors with the
assigned covariances realize their sum. This cone is closed
since the positive semidefinite summands in a converging
sum stay bounded. Thus both Gaussian minima exist. A large
multiple of the identity always has finite cost.

\section{Extracting a weighted partition from a Gaussian law}
\label{sec:integer}
This section proves \eqref{eq:ginteger}. Write \(N=nK\),
repeat each \(\ell_i\) on its \(n\) rows and let \(\Delta\)
be diagonal with entries \(\delta_i=e^{-\ell_i}\) in these
positions. To keep notation short, an individual row will
be denoted by \(q\), and \(i(q)\) gives its original index.
The target in coordinates \((U,\Delta^{-1}(U-V))\) has
covariance
\[
 T_\Delta=\begin{pmatrix} I&\Delta\\\Delta&2I\end{pmatrix},
\]
bounded above and below by absolute positive multiples of
the identity. These comparisons use only \(0<\delta_i\le1\).

\subsection{The two costs of a singular value}
For a full-row-rank matrix \(A\) define
\[
 L_\pm(A)=\sum_j(\pm\ln \sigma_j(A))_+,
\]
where \(\sigma_j(A)\) are its singular values. Realize a
candidate by a loading matrix \(A\) in the displayed
coordinates, acting on independent standard normals. We may
center the candidate. For \(0<\gamma\le1/2\), put
\(a_\gamma=-\ln\gamma/(2(1-\gamma))\).
The scalar summand in \eqref{eq:spectral} satisfies
\begin{align}
 (s-a_\gamma)_++t(-s)_+-\ln2
  &\le \tfrac12 f(e^{2s})\notag\\
  &\le s_++t(-s)_+ .
 \label{eq:profile}
\end{align}
For \(s\ge0\), use nonnegativity and retain
\(\gamma e^{2s}\) in the logarithm for the lower bound.
For \(s<0\), retain \(1-\gamma\). The upper bound follows
by bounding the convex combination by its larger argument.
The actual log singular values in the divergence are those
of \(T_\Delta^{-1/2}A\), each within an absolute constant
of the corresponding log singular value of \(A\).
Thus we may use \eqref{eq:profile} on \(A\) at an additive
cost \(O(N)\), uniform in \(\gamma\).

Write \(A=\binom{U_*}{D}\) in these coordinates. The first
block loads \(U\) and \(D\) loads the normalized difference.
Let \(\Pi_l\) be the orthogonal coordinate projection onto
input columns from source \(l\). Since each source contributes
to exactly one of the two sides of every pair,
\begin{equation}
 (U_*)_{q,:}=\delta_{i(q)}
     \sum_{l=1}^m a_{i(q),l}\,D_{q,:}\Pi_l .
 \label{eq:loading}
\end{equation}
Let \(\sigma_j>0,\ j\in[N]\), be the singular values of
\(D\), and put \(u_j=(\ln\sigma_j)_+\). For a map
\(\pi:[N]\to[N]\) call the assignment valid when the
rows assigned to each \(j\) are independent. Define
\[
      D_*(u)=\min_{\pi\ {\rm valid}}
                 \sum_q(\ell_{i(q)}-u_{\pi(q)})_+ .
\]
Since at most \(N\) batches are needed, such assignments exist.

\begin{lemma}[Deficit in the first block]\label{lem:det}
For a constant depending only on the original list,
\begin{equation}
                 L_-(U_*)\ge D_*(u)-O(N).
 \label{eq:minors}
\end{equation}
\end{lemma}
\begin{proof}
Choose orthonormal systems of left and right singular
vectors so that \(D=\sum_{j=1}^N\sigma_j v_j z_j^\top\).
We form an \(N\)-by-\(Nm\) matrix \(Y\)
in \(N\) column blocks, each of width \(m\), by
\begin{equation}
       Y_{q,(j,l)}
        =e^{-\ell_{i(q)}}\sigma_j v_j(q) a_{i(q),l}.
 \label{eq:Yload}
\end{equation}
Then \(U_*=Y H\), with rows of \(H\) given by
\(z_j^\top\Pi_l\). We have
\(H^\top H=\sum_l\Pi_l(\sum_j z_jz_j^\top)\Pi_l\preceq I\).
Consequently \(L_-(U_*)\ge L_-(Y)\).

Let \(S=(I+YY^\top)^{-1/2}\). Its singular value
normalization gives
\begin{equation}
 e^{-L_-(Y)}
 \le 2^{N/2}\det(SYY^\top S)^{1/2}.
 \label{eq:normalize}
\end{equation}
We bound each \(N\)-column minor of \(SY\). For every
original record \(i\) and direction \(j\) with
\(\ell_i>u_j\), replace the factor
\(e^{-(\ell_i-u_j)}\) in \eqref{eq:Yload} by a formal
variable \(x_{ij}\), leaving the factor
\(\sigma_j e^{-u_j}\le1\) in place. Call the result
\(Y(x)\). Use the \emph{fixed} matrix \(S\) above, formed
before any replacement.

Each variable changes only the \(n\) rows of one record
within one column block, by a matrix of rank at most one.
Every selected determinant of \(SY(x)\) is therefore
multilinear in at most \(KN\) variables. Its coefficients
are bounded by \(C_0^N\) for a constant \(C_0\) independent
of \(n\). To see the bound, set all variables to arbitrary
signs. On the rows of one record \(i\), the change from
\(Y\) is the restriction of the orthogonal matrix \((v_j)_j\),
followed by a diagonal matrix of norm at most two and the
map sending coordinate \(j\) to the block \(a_i\) times
that coordinate. Its norm is at most \(2\sqrt m\).
Stacking the \(K\) record groups gives
\[
 \|SY(x)\|\le \|SY\|+\|S\|\,\|Y(x)-Y\|
                      \le 1+2\sqrt{Km}=C_0.
\]
The determinant is at most \(C_0^N\) in absolute value
on the sign cube. Averaging it there against the product
of the signs of a monomial extracts that coefficient.

We now use the support of this polynomial. For a selection
\(B\) of \(N\) columns,
\[
          \det((SY(x))_{:,B})=\det(S)\det(Y(x)_{:,B}).
\]
Expand the latter determinant by its column blocks. Each
term assigns to a block as many rows as the number of its
selected columns. Factoring out the row multipliers leaves
a minor of the incidence matrix in that block. A nonzero
term thus assigns independent rows to each block and uses
the variable \(x_{ij}\) exactly when a row of record \(i\)
is assigned to \(j\) with \(\ell_i>u_j\). Two copies
of that record in the same block would give a zero minor.
Every monomial with nonzero coefficient comes from at
least one such term. On restoring the original values its
absolute value is at most \(e^{-D_*(u)}\).

There are at most \(2^{KN}\) monomials per minor and at
most \(2^{mN}\) column selections. The Cauchy--Binet
formula in \eqref{eq:normalize} now gives
\(e^{-L_-(Y)}\le e^{O(N)}e^{-D_*(u)}\).
It is important here that one variable represents a whole
record group in a column block. Counting assignments of
individual copies directly could cost \(O(N\ln N)\)
in the logarithm.
\end{proof}

\subsection{The Gaussian lower bound}
Interlacing for the row submatrices \(D,U_*\) gives
\begin{align*}
 \sum_j(\ln\sigma_j(A)-a_\gamma)_+
      &\ge\sum_{j=1}^N(u_j-a_\gamma)_+,\\
 L_-(A)&\ge L_-(U_*).
\end{align*}
For the second inequality compare the \(N\) smallest singular
values of \(A\) to the singular values of \(U_*\).
Put \(u_j'=(u_j-a_\gamma)_+\). Since changing the
threshold of an assigned row costs at most \(a_\gamma\),
\[
 D_*(u')\le D_*(u)+N a_\gamma .
\]
The product \(t a_\gamma\) stays bounded for
\(0<\gamma\le1/2\). Equations \eqref{eq:profile} and
\eqref{eq:minors} therefore yield
\begin{align*}
 D_\gamma(G^{\otimes n}\Vert P)
  &\ge\sum_j u_j'+tD_*(u')-O(N)\\
  &\ge\mathsf G_{n,t}(\ell)-O(N).
\end{align*}
The second inequality uses the minimizing assignment for
\(D_*(u')\) and then optimizes each nonempty batch
threshold separately. At \(\gamma\ge1/2\) use the bound
at \(1/2\) and monotonicity. This proves the lower part
of \eqref{eq:ginteger}.

\subsection{Attaining the weighted cost}
In a batch \(J\), choose a minimizing \(u\) in
\eqref{eq:batch} and put
\(\lambda_i=\exp(-(\ell_i-u)_+)\). For \(t=1\) always
take \(u=\max_{i\in J}\ell_i\).
Give every source an independent standard normal \(Z_l\).
Use fresh standard normals \(\eta_i\) at source \(m\)
and let
\begin{align}
 U_i&=\lambda_i\sum_{l\in A_i} Z_l,\notag\\
 V_i&=-\lambda_i\sum_{l\notin A_i} Z_l+\delta_i\eta_i .
 \label{eq:gcode}
\end{align}
Use fresh inputs across batches. In the coordinates used
above, temporarily divide the first block by the respective
\(\lambda_i\). For coefficients \(x,y\) the resulting
linear combination has variance
\[
  \|F_*^\top x+(\textstyle\sum_i y_i\lambda_i/\delta_i)\one\|^2
                      +\|y\|^2
\]
with \(F_*\) the incidence matrix of this batch.
Its rows and \(\one^\top\) are independent because the last
column vanishes. Thus the least singular value of the
loading matrix is bounded below uniformly. Its covariance
determinant is at most a constant times \(e^{2u}\) by the
Schur complement, since the lower block is identity plus
a rank-one matrix with norm at most \(|J|e^{2u}\).
All constants are uniform over batches from this fixed list.

Restoring the scales \(\lambda_i\) can only decrease
\(L_+\), and increases \(L_-\) by at most
\(\sum_{i\in J}(\ell_i-u)_+\). For the latter statement use
\(L_+-L_-=\frac12\ln\det(AA^\top)\) and the exact determinant
change. The upper part of \eqref{eq:profile} proves the
claimed cost for \(\gamma\le1/2\). If \(\gamma\ge1/2\)
all \(\lambda_i=1\), and a fixed dilation makes the
candidate covariance dominate the target. The maximum
divergence is then half the log determinant ratio, at most
\(u+O(1)\) per batch. Adding over independent batches proves
\eqref{eq:ginteger}.

\section{Dividing records into digits}\label{sec:fraction}
We prove \eqref{eq:fullcost}. First an entropy inequality
prices agreement after quantization. Then finite-field
digits give a near-optimal construction whenever the two
fractional bounds agree.

\subsection{A matching inequality}
Let \(U_z\) be uniform on matching arrays of \(K\) independent
symbols, with \(M_i\) possible values for symbol \(i\) and
\(z_i=\ln M_i\). For every feasible discrete law \(Q\) and
\(0<\gamma\le1/2\),
\begin{equation}
                  D_\gamma(U_z\Vert Q)\ge F_b(z,t).
 \label{eq:discl}
\end{equation}
Finite source alphabets suffice for finite outputs
\cite{Rosset}. Indeed approximate each input successively
by a finite average of its conditional output vectors,
reducing the average to at most one more than the number
of possible outputs by affine dependence. At those
cardinalities there are finitely many maps, and compactness
gives the limiting law.

For any probability \(S\ll U_z\) of finite divergence from
\(Q\), reweight the independent inputs by \(S(x)/Q(x)\)
at output \(x\). Their relative entropy from the former
product law is \(D(S\Vert Q)\). For nonempty \(F\), merge
equal incidence columns on \(F\), obtaining \(b(F)+1\) blocks
\(Y\). The total correlation \(\TC(Y)=\sum_l H(Y_l)-H(Y)\)
is at most \(D(S\Vert Q)\) by the chain rule \cite{W}.
Write \(W_F\) for the common records on \(F\). Deleting
any one block leaves one side of every cut observable.
Thus
\begin{align*}
 H_S(W_F)&\le H(Y)-\sum_l H(Y_l\mid Y_{-l})\\
         &\le b(F)\TC(Y).
\end{align*}
The first inequality uses the chain rule conditional on
\(W_F\), the second subadditivity on \(Y_{-l}\).
In a fixed order put \(u_i=H_S(W_i\mid W_{<i})\).
Then \(u(F)\le H_S(W_F)\), so \(D(S\Vert Q)\ge R_b(u)\)
and \(D(S\Vert U_z)=\sum_i(z_i-u_i)\).
Normalizing \(U_z^\gamma Q^{1-\gamma}\) gives
\[
 D_\gamma(U_z\Vert Q)=\inf_{S\ll U_z}
     \{D(S\Vert Q)+t D(S\Vert U_z)\}.
\]
This proves \eqref{eq:discl}, including disjoint supports
by the infinite-value convention.

On repeating the list \(n\) times with the same precisions,
each \(F_a\) in \eqref{eq:LP} scales by \(n\). Indeed
\(R_a\) on a repeated list depends only on the sums of
the retained rates of the copies of each original record.
One may include all copies in a maximizing sublist because
this changes neither its rank nor its column count. Average
the rates over copies and use homogeneity. Also \(F_a\)
is nondecreasing and \(1\)-Lipschitz in the \(\ell_1\) norm,
by clipping a minimizing vector when rates decrease and
keeping it when rates increase.

\subsection{A bound uniform in the order}
Quantize each coordinate \(X\) of record \(i\) to
\(\floor{M_i\Phi(X)}\), where \(M_i=\floor{e^{\ell_i}}\)
and \(\Phi\) is the standard normal distribution function.
Write \(M=\prod_i M_i\). For the one-copy quantized target
law \(q\), every first word \(u\) has mass \(M^{-1}\).
Furthermore
\begin{align}
 q(u,u+z)&\le M^{-1}\prod_i\omega(z_i),\notag\\
 \omega(l)&=\min\{1,2e^{-(|l|-3)_+^2/2}\},\qquad z\in\mathbb Z^K .
 \label{eq:tail}
\end{align}
Indeed, conditional on a first coordinate \(x\), its
counterpart is \(\rho_i x+\sqrt{1-\rho_i^2}\,Z\) for an
independent standard normal \(Z\). If \(M_i\ge2\) then
\(\rho_i\ge1/2\) and
\(|\Phi(\rho_i x)-\Phi(x)|\le2\delta_i^2\) uniformly in
\(x\), using \(\sup_y |y|\Phi'(y)\le1\).
The noise changes \(\Phi\) by at most \(\delta_i |Z|\).
The quantized difference is bounded by \(3+|Z|\), also
true trivially for \(M_i=1\). Conditional independence
gives \eqref{eq:tail}.

Use the product of these bounds on \(n\) copies.
For the quantized candidate \(p\) and each displacement
vector \(z\) on all \(N\) records, shift second labels by
\(-z\) modulo their sizes. This local operation gives matching
mass at least \(p(u,u+z)\) at \(u\), with invalid labels
assigned zero mass. Apply \eqref{eq:discl} to the shifted
candidate and sum over displacements to obtain
\begin{align*}
 &\sum_{u,v} q^{\otimes n}(u,v)^\gamma p(u,v)^{1-\gamma}\\
 &\quad\le\left(\sum_{l\in\mathbb Z}\omega(l)^\gamma\right)^N
 \exp\{-n(1-\gamma)F_b((\ln M_i)_i,t)\}.
\end{align*}
Data processing and \(|\ln M_i-\ell_i|\le\ln2\) prove
the lower bound with uniform \(O(n)\) error on
\(1/m\le\gamma\le1/2\). Use monotonicity above \(1/2\).
Below \(1/m\), the full list gives
\(R_b(u)\ge\sum_i u_i/(m-1)\), so \(F_b(\ell,t)=t\sum_i\ell_i\).
The identity \(D_\gamma(G\Vert P)/t=D_{1-\gamma}(P\Vert G)\)
and monotonicity extend the bound from \(1/m\) to every
smaller positive order with uniform error.

\subsection{A digit construction}
For the upper bound one copy suffices, using fresh inputs
across copies. Fix a prime \(p_0\) preserving every nonzero
minor of the incidence matrix. For \(u\) minimizing
\eqref{eq:LP} with \(a=d\), take
\(b_i=\floor{u_i/\ln p_0}\) copies of row \(i\). At \(t=1\)
take \(u=\ell\). Edmonds' partition criterion \cite{Ed}
divides these copies into at most
\(\ceil{R_d(u)/\ln p_0}\) independent batches over this
field. Indeed one can include all copies of each selected
row when checking the rank constraint.

In each batch every source supplies an independent uniform
field digit. Each first terminal reports its side's sum,
and the other reports the negative of the complementary sum.
The first reports are independent uniform digits by row
independence. The total sum is independent of them because
the last source occurs in none of the rows. Use independent
inputs across batches. With probability at least
\(e^{-R_d(u)}/p_0\), all totals vanish, in which case
the records agree and carry independent uniform labels
of sizes \(N_i=p_0^{b_i}\).

For \(0<\gamma\le1/2\), let each label of record \(i\)
index one of \(N_i\) disjoint intervals of length
\(\delta_i\) in \([0,1]\), possible since
\(N_i\delta_i\le1\). At each terminal draw uniformly
inside its indicated interval using private coins.
Write \(S\) for the conditional law given that the totals
vanish and \(P\) for the whole proposal. Then
\begin{align*}
 D(S\Vert P)&\le R_d(u)+\ln p_0,\\
 D(S\Vert G)&\le\sum_i(\ell_i-\ln N_i)+O(1).
\end{align*}
For the second inequality the matched pair has density
\(1/(N_i\delta_i^2)\) on the indicated squares. There
the target density is bounded below by a constant times
\(1/\delta_i\) since \(|x-y|\le\delta_i\), \(|x+y|\le2\).
Jensen under \(S\) bounds \(D_\gamma(G\Vert P)\) by
\(D(S\Vert P)+t D(S\Vert G)\). Substitution proves
the upper estimate in \eqref{eq:fullcost}.

At \(\gamma\ge1/2\), use the same labels with \(u=\ell\).
For one pair omit its index and change variables to
\(z=\Phi(x/2)\), \(z'=\Phi(y/2)\). The transformed target
density is bounded above by
\[
       \frac4\delta\exp[-3\pi(z-z')^2/(2\delta^2)] .
\]
Indeed its prefactor is \(4/(\delta\sqrt{1+\rho})\).
The coefficients of \((x+y)^2,(x-y)^2\) in the negative
logarithm are \(1/(4(1+\rho))-1/16\) and
\(1/(4\delta^2)-1/16\), respectively. Use
\(|z-z'|\le |x-y|/(2\sqrt{2\pi})\).

For label \(j\in\{0,\ldots,N_i-1\}\) generate each endpoint
independently with density on the unit interval proportional
to \(\exp(-N_i^2(z-(j+1/2)/N_i)^2)\). Pull it back to the
real line. In transformed coordinates the uniform
common-label mixture has density at least
\[
      \frac{N_i}{\pi\sqrt e}\exp[-N_i^2(z-z')^2/2].
\]
Keep only the center nearest the midpoint. It is within
\(1/(2N_i)\), and each normalizing integral is at most
\(\sqrt\pi/N_i\). Since \(1/p_0<N_i\delta_i\le1\), the
target-to-mixture ratio is at most \(4p_0\pi\sqrt e\).
Multiplying over pairs and accounting for agreement gives
a maximum divergence of at most \(R_d(\ell)+O(1)\).
This completes the proof of Theorem~\ref{th:rates}.

\subsection{An exact leading rate beyond matching rank bounds}
The fractional bounds can differ. We give a variational
formula in this case to distinguish the existence of a rate
from the problem of evaluating it. It extends the equal-rate
common-function formula in \cite{priorB}. A related analysis
of finite records \cite{selection} uses the same rate in a
different problem with a central selector.

Let \(Y_1,\ldots,Y_m\) have any finite \emph{joint} law.
For each \(i\), let \(Z_i\) be a common function of
\(Y_{A_i}\) and \(Y_{A_i^c}\), determined by either side
almost surely. For \(v\ge0\) define
\begin{align}
 \chi(v)&=\inf\{a\TC(Y):a>0,\ 
                 a H(Z_F)\ge v(F)\ \text{for all }F\},\notag\\
 \chi_t(v)&=\min_{0\le u\le v}
             \{\chi(u)+t\textstyle\sum_i(v_i-u_i)\}.
 \label{eq:chi}
\end{align}
The infimum in the first line ranges over the indicated
laws and functions. The number of values of each \(Y_l\)
can vary. These dependent inputs are used for a change of
measure only. The function \(\chi\) is nondecreasing and
homogeneous. It is subadditive by taking independent products
of witnesses, replacing two scales \(a,a'\) by
\(\ceil{ja},\ceil{ja'}\) copies at common scale \(1/j\)
and letting \(j\) grow. Copying a fair bit to one source
on each side of one cut gives \(\chi(e_i)\le1\), using
scale \(1/\ln2\). Hence \(\chi,\chi_t\) are \(1\)-Lipschitz
in the \(\ell_1\) norm, and \(\chi_1=\chi\).
Deletion as above gives \(\chi\ge R_b\).

\begin{proposition}\label{prop:chi}
For the original list, as \(L=\max_i\ell_i\to\infty\),
\begin{equation}
        B_{\gamma,n}/n=\chi_t(\ell)+o(L)
 \label{eq:chicost}
\end{equation}
uniformly over precisions, orders and positive copy counts.
No finite cardinality bound on the optimizing auxiliary
inputs is asserted.
\end{proposition}
\begin{proof}
In the proof of \eqref{eq:discl}, group the \(n\) matching
symbols of each record into a word \(W_i\) before defining
the conditional entropies \(u_i\). The tilted inputs give
a witness with common functions \(W_i\), so
\(D(S\Vert Q)\ge\chi(u)\) for the original \(K\) cuts.
Thus the discrete bound strengthens to
\(\chi_t(nz)=n\chi_t(z)\) on the repeated list.
The argument using \eqref{eq:tail} then proves the lower
bound up to \(O(1)\) per copy. The small orders are covered
as before since \(\chi\ge R_b\).

It suffices to prove a pointwise matching statement for
one copy. For \(u\in[0,1]^K\) and label sizes
\(M_i=\floor{\exp(Lu_i)}\), independent inputs can give
every matching word probability at least
\begin{equation}
              \frac{\exp(-L\chi(u)-o(L))}{\prod_i M_i}.
 \label{eq:bins}
\end{equation}
First fix \(u\), omit zero coordinates and choose a witness
at cost less than \(\chi(u)+\epsilon\) with strict slack
on all nonempty subsets, by slightly increasing its scale.
Write \(\nu\) for the auxiliary law and \(\mu\) for the
product of its marginals. In \(j=\ceil{La}\) copies under
\(\nu\), retain tuples for which
\[
\begin{aligned}
 \ln(\dd\nu^j/\dd\mu^j)&\le L(\chi(u)+2\epsilon),\\
 -\ln\Pr_\nu(Z_F^j=z_F^j)&\ge L(u(F)+\eta)
\end{aligned}
\]
for every nonempty \(F\) and a sufficiently small fixed
\(\eta>0\). The second line uses the \(j\)-fold law.
The retained mass \(b\) tends to one by the law of large
numbers. Let \(p\) be the resulting subprobability on
strings of common functions.

Use independent random binning of each string into \(M_i\)
bins, with the same map at both of its terminals, as in
\cite{OSRB}. For the binned mass \(p'\) and \(M=\prod_i M_i\),
the collision calculation gives
\begin{align*}
 \E\big[M\sum_w(p'(w)-b/M)^2\big]
   &\le\sum_{F\ne\emptyset} e^{Lu(F)}\sum_z p_F(z)^2\\
   &\le(2^K-1)e^{-L\eta}.
\end{align*}
Indeed two tuples agreeing at exactly the positions in
\(J\) collide with probability \(M^{-1}\prod_{i\in J}M_i\).
Expand this product using \(M_i=1+(M_i-1)\).
The empty term cancels. Thus there are fixed maps for which
at least half the bin tuples have mass at least \(1/(2M)\).
Replacing \(\nu^j\) by \(\mu^j\) retains that much matching
mass times \(\exp[-L(\chi(u)+2\epsilon)]\) on these tuples.
Use arbitrary decoder extensions off the original support.
A list of \(1+\ceil{\log_2 M}\) tuples of coordinate
permutations covers all words by images of the good set,
by the union bound for uniform permutations. Each terminal
guesses an index independently. For a given word a prescribed
successful set of guesses costs only \(O(\ln(L+1))\) in
the log probability. Letting \(\epsilon\) tend to zero proves
\eqref{eq:bins}. Uniformity follows by rounding \(u\)
up on a fixed finite grid and mapping the larger labels
as evenly as possible onto the desired ones. The normalized
mass loses at most a factor \(2^K\) and the rate change
is controlled by Lipschitz continuity. Then let the mesh
decrease.

Finally choose \(u\) minimizing \eqref{eq:chi} for
\(v=\ell/L\), taking \(u=v\) at \(t=1\).
In the interval construction above, \eqref{eq:bins}
gives a lower bound on the proposal density by the
uniform matching mixture times \(\exp(-L\chi(u)-o(L))\).
Use that mixture as \(S\) for the Jensen bound.
At higher orders use the full-line kernels with
\(M_i=\floor{e^{\ell_i}}\), so that \(M_i\delta_i>1/2\).
In either case the cost is at most
\(L\chi_t(\ell/L)+o(L)\). Independent copies suffice for
the upper bound.
\end{proof}

\section{What pooling can and cannot remove}\label{sec:pool}

\subsection{Three sources}
After orienting the cuts in \eqref{eq:network} and dropping
the last column of zeros, we obtain the rows \((1,0)\),
\((0,1)\) and \((1,1)\). Every two are independent.
Both rank bounds in \eqref{eq:LP} use the same function
\begin{equation}
         R(u)=\max\{\max_i u_i,\ (u_1+u_2+u_3)/2\}.
 \label{eq:triangle}
\end{equation}
For \(t=1\) and equal precisions \(L\), all \(3n\) records
can be grouped into \(\ceil{3n/2}\) batches by pairing distinct
types. This is optimal by rank. For precisions \((2L,L,L)\)
every copy of the first record needs a separate batch of
cost \(2L\). At most \(n\) of the remaining \(2n\) records
can fit in those batches. The others cost at least
\(\ceil{n/2}L\). Pair the first records with a nearly equal
number of records of the other two types and pair off the
remaining ones to attain equality. This proves
\eqref{eq:lead} and the equal-precision comparison.
Figure~\ref{fig:packing} shows the case of two copies.
More generally each pair of distinct types in the
\((2,1,1)\) example saves \((2t-1)_+\) in units of \(L\)
over singleton batches. No three rows fit together, so
\[
   \mathsf G_{n,t}(2,1,1)=4nt-\floor{3n/2}(2t-1)_+ .
\]
The fractional cost is \(\min(4t,2)\), by the half-total
lower bound and the all-or-none choices in
\eqref{eq:triangle}. The pooled leading coefficients
differ throughout \(\gamma>1/3\).

\begin{figure}[t]
\centering
\begingroup\setlength{\unitlength}{1pt}\footnotesize
\begin{picture}(242,126)
\color{navy}
\put(4,117){\makebox(0,0)[l]{\textbf{Gaussian proposal}}}
\put(235,117){\makebox(0,0)[r]{\(2L+2L+L=5L\)}}
\put(5,90){\framebox(88,17){\(A_1\)}}
\put(5,73){\framebox(44,17){\(B_1\)}}
\put(99,90){\framebox(88,17){\(A_2\)}}
\put(99,73){\framebox(44,17){\(C_2\)}}
\put(193,90){\framebox(44,17){\(B_2\)}}
\put(193,73){\framebox(44,17){\(C_1\)}}
\color{grid}\linethickness{.45pt}
\put(5,63){\line(1,0){232}}
\color{teal}
\put(4,52){\makebox(0,0)[l]{\textbf{Digit proposal}}}
\put(235,52){\makebox(0,0)[r]{\(L+L+L+L=4L\)}}
\put(5,25){\framebox(44,17){\(A_1'\)}}
\put(5,8){\framebox(44,17){\(B_1\)}}
\put(55,25){\framebox(44,17){\(A_1''\)}}
\put(55,8){\framebox(44,17){\(C_1\)}}
\put(105,25){\framebox(44,17){\(A_2'\)}}
\put(105,8){\framebox(44,17){\(B_2\)}}
\put(155,25){\framebox(44,17){\(A_2''\)}}
\put(155,8){\framebox(44,17){\(C_2\)}}
\end{picture}
\endgroup
\caption{Two copies of the three-cut target at \(t=1\).
Each stack is one batch. The widths give the precisions of
records \(A,B,C\), respectively \(2L,L,L\).
A Gaussian batch pays its maximum precision. Splitting the
digits of each \(A\) into two groups of precision \(L\)
allows four equal-cost batches. Subscripts index copies.
The displayed costs omit bounded terms.}
\label{fig:packing}
\end{figure}

\begin{corollary}[A finite precision certificate]\label{cor:finite}
With the three singleton cuts, take the exact correlations
\[
 (1-2^{-512},\ 1-2^{-256},\ 1-2^{-256}).
\]
For every positive integer \(n\),
\[
   \frac{B^{\rm G}_{1/2,n}}{n}>284\ln 2,\qquad
   \frac{B_{\infty,n}}{n}<271\ln 2 .
\]
In particular, the ratio of optimal order-two likelihood
second moments, Gaussian over unrestricted, exceeds
\(2^{13n}\).
\end{corollary}
\begin{proof}
Here \(\ell=(2L,L,L)\) with \(L=128\ln2\). At order
one half, the summand in \eqref{eq:spectral} equals
\(\ln\cosh s\ge|s|-\ln2\) at \(x=e^{2s}\).
All eigenvalues of \(T_\Delta\) lie between \(1/3\)
and \(3\). Thus the total loss from using the unwhitened
absolute log singular values is at most
\(2N\ln(2\sqrt3)=N\ln12\), with \(N=3n\).
In \eqref{eq:normalize} and the subsequent determinant
expansion the factor per row is bounded by
\[
        2^{(1+m)/2+K}(1+2\sqrt{Km})=224.
\]
Interlacing and the assignment bound now give
\(B_{1/2,n}^{\rm G}\ge (5/2)nL-3n\ln(12\cdot224)\).
Since \(12\cdot224<2^{12}\), this proves the first assertion.

Use binary digits for the other direction, since all
nonzero minors here are units. For each copy, pair the
256 digits of the first record with 128 digits of each
of the other two. The matching cost is exactly \(256\ln2\)
on the event used in the construction. All three label
sizes satisfy \(N_i\delta_i=1\), so the endpoint smoothing
factor is at most \(4\pi\sqrt e<2^5\) per record.
Take products across copies and use order monotonicity.
\end{proof}

\subsection{The pooled Gaussian cost}
Let \(\mathcal I\) be the family of nonempty independent
subsets of the original labeled rows. Define
\begin{equation}
 \mathsf G_{\infty,t}(\ell)=
  \min_{\substack{x_J\ge0\\\sum_{J\ni i} x_J=1\ (\forall i)}}
          \sum_{J\in\mathcal I} x_J c_t(J) .
 \label{eq:gfrac}
\end{equation}
The infinity subscript indicates the copy limit. It is
independent of the divergence order convention.
The batch counts divided by \(n\) in any integral partition
are feasible in \eqref{eq:gfrac}. Conversely there is an
optimal rational vertex since the constraints are rational.
At any multiple of its common denominator the vertex is
realized by a partition, assigning unused copies of each
row to the required batches. Treating a bounded remainder
by singleton batches proves
\begin{equation}
 \lim_{n\to\infty}\mathsf G_{n,t}(\ell)/n
                       =\mathsf G_{\infty,t}(\ell).
 \label{eq:blocklp}
\end{equation}
This relaxation allows fractional numbers of \emph{whole}
batches. In \eqref{eq:LP} the rates themselves can be
divided across batches. The difference is seen already in
\eqref{eq:lead}.

\subsection{An upper bound for every number of copies}
Write \(H_j=\sum_{l=1}^j 1/l\), with \(H_0=0\), within
this subsection. The difference between the two notions
of fractional cost has a sharp logarithmic scale.
\begin{proposition}\label{prop:log}
For \(0<t\le1\) and \(n\ge1\),
\begin{align}
 F_d(\ell,t)&\le\mathsf G_{\infty,t}(\ell)
          \le\mathsf G_{n,t}(\ell)/n,\notag\\
 \mathsf G_{n,t}(\ell)/n
       &\le (1+H_{nK-1}-H_{n-1})F_d(\ell,t).
 \label{eq:logfinite}
\end{align}
In particular
\begin{equation}
 \mathsf G_{\infty,t}(\ell)\le(1+\ln K)F_d(\ell,t).
 \label{eq:logpool}
\end{equation}
\end{proposition}
\begin{proof}
For the first inequality take any fractional partition in
\eqref{eq:gfrac} and minimizing thresholds \(r_J\) in
\eqref{eq:batch}. Retain the rate
\(u_i=\sum_{J\ni i}x_J\min(\ell_i,r_J)\).
Since \(|J\cap F|\le d(F)\),
\(R_d(u)\le\sum_J x_J r_J\). Adding the discarded-rate
charge proves the inequality. The next bound is immediate
from the fractional partition.

For the upper bound take \(u\) minimizing \eqref{eq:LP}
with \(a=d\) and put \(T=R_d(u)\). It suffices to partition
the retained rates at batch cost \(\max_{i\in J}u_i\), since
\[
 c_t(J)\le\max_{i\in J}u_i+t\sum_{i\in J}(\ell_i-u_i).
\]
If \(T=0\) take singleton batches. Otherwise put
\(p_i=u_i/T\). Give each copy of row \(i\) permission to
use any one of the first \(k_i\) batches, where
\[
         k_i=\min(nK,\ceil{n/p_i})
\]
and \(k_i=nK\) when \(p_i=0\). This permits many batches
for a low-precision row and few for a high-precision one.

We verify feasibility by the independent representative
criterion of Rado \cite{Rado}. In a direct sum of \(nK\)
blocks associate to a copy of row \(i\) the subspace of
vectors that are multiples of \(a_i\) in the first \(k_i\)
blocks and zero thereafter, with a separate multiplier in
each block. For any set \(F\) of copies let \(F_j\) consist
of its copies eligible for batch \(j\), evaluating rank
on the corresponding rows. The dimension of the subspace
sum is \(\sum_j d(F_j)\). If a copy has \(k_i=nK\) this
is at least \(nK\). Otherwise, since each original index
appears at most \(n\) times and \(p(A)\le d(A)\) for
every sublist \(A\) of original rows,
\begin{align*}
 \sum_j d(F_j)&\ge\sum_j\sum_{q\in F_j}p_{i(q)}/n\\
             &=\sum_{q\in F} k_{i(q)}p_{i(q)}/n\ge |F|.
\end{align*}
For clarity, the dimension condition gives independent
representatives by induction. If a nonempty proper subfamily
attains equality, solve it first and quotient by its span.
The remaining dimension conditions follow by taking unions
with that subfamily. Otherwise quotient by any nonzero
representative of one member, using strict slack on the
remaining subfamilies. The one-member case is immediate.
Expand a nonzero maximal minor of these representatives
by their block components. A nonzero term assigns one
allowed block to each row with independence in every block.

Each of the first \(n\) batches costs at most \(T\).
For \(j>n\) every eligible row has \(p_i<n/(j-1)\), so
the cost is at most \(nT/(j-1)\). Summing and dividing
by \(n\) proves \eqref{eq:logfinite} after restoring the
discarded-rate charge. Letting \(n\) increase proves
\eqref{eq:logpool}.
\end{proof}

\subsection{A construction with sharp logarithmic growth}
\begin{proof}
We prove Theorem~\ref{th:unbounded}. Fix \(t_0=t_{\gamma_0}>0\).
For an integer \(h\ge2\) choose \(d=3h^2\ge1/t_0\)
and \(J=2^h\). For \(1\le j\le J\) put \(r_j=j^h\)
and \(v_j=1/r_j\).
Take \(J\) disjoint groups of \(d\) sources and one more
source in none of the first sides. In group \(j\) take
\(r_j\) disjoint bases of binary incidence rows of length
\(d\). Such bases exist. A proper subspace contains at
most \(2^{d-1}\) binary vectors by an injective coordinate
projection. Since \(d r_J\le2^{d-1}\), we can successively
remove bases from the nonzero binary vectors, always leaving
enough vectors to span until the last selection.

A first side is the indicated subset of its group and the
opposite side is its complement in the \emph{whole} network.
The cuts are distinct. Assign precision \(L v_j\) to every
row of group \(j\). Write \(v\) for the resulting vector
of coefficients. On each group, every sublist of rank
\(a\) meets each basis in at most \(a\) rows. Thus its total
coefficient is at most \(a\). Ranks add across groups, so
\(R_d(v)=1\). The columns of the full group are distinct
and nonzero within the group by full rank, and every outside
column is zero. Hence if \(F_j\) denotes that group of rows,
\(b(F_j)=d\). For \(0\le u\le v\) and \(t\ge t_0\),
\[
 R_b(u)+t\sum_i(v_i-u_i)\ge v(F_j)/d=1 .
\]
Consequently \(F_b(v,t)=F_d(v,t)=1\).

At heights \(v_{j+1}<x<v_j\) in \eqref{eq:batch},
with \(v_{J+1}=0\), a batch containing \(a\) rows of
group \(j\) contributes at least \(a/d\) to the integrand
because \(a\le d\) and \(t\ge1/d\).
Summing over batches and dividing by \(n\) gives at least
\(r_j\). To attain this bound at all heights, place the
\(n r_j\) bases of group \(j\) in the first \(n r_j\)
positions of one common list, taking unions across groups.
Disjoint coordinate support preserves independence. Every
occupied level includes a whole basis in each batch that
reaches that level, so it pays exactly its maximum precision.
Thus for \emph{every} \(n\),
\begin{align}
 \mathsf G_{n,t}(v)/n
   &=\sum_{j=1}^J r_j(v_j-v_{j+1})\notag\\
   &=\sum_{j=1}^J\left[1-(1-1/j)^h\right].
 \label{eq:groups}
\end{align}
For example, \(h=2\) uses 49 sources and 360 distinct
cuts. It gives \(395/144\) against one for all \(n\) when
\(t\ge1/12\). The supplement constructs all 360 rows.

Each summand is at least \(h/(j+h)\), by
\((1-1/j)^h\le e^{-h/j}\le(1+h/j)^{-1}\).
The sum is therefore at least
\[
 h\ln\frac{J+h+1}{h+1}=h^2\ln2-O(h\ln h).
\]
The number of rows \(K_h=d\sum_{j=1}^J j^h\) lies
between \(d2^{h^2}\) and \(d2^{h^2+h}\).
Hence the ratio in \eqref{eq:groups} is at least
\((1-o(1))\ln K_h\). For any \(K_h<K<K_{h+1}\), add
\(K-K_h\) independent singleton rows on fresh sources,
each of precision \(L\). Their copies fit in the first
\(n\) batches, which already cost \(L\) each. The fractional
bounds remain one in units of \(L\), and
\(\ln K_{h+1}/\ln K_h\to1\). The upper bound
\eqref{eq:logfinite} is at most \(1+\ln K+1/n\) times
the fractional cost by integral comparison.
This proves \eqref{eq:sharp}.

Finally choose \(h\) large enough that \eqref{eq:groups}
exceeds \(A\), then choose \(L\) to absorb the uniform
additive errors in Theorem~\ref{th:rates}. This yields
\eqref{eq:unbounded} simultaneously for every \(n\).
\end{proof}

\subsection{Equal precisions and the order transition}
The same partition law simplifies at \(\ell=L\one\).
Write \(h_d(r)=\max_F(|F|-r d(F))\), allowing
\(F=\emptyset\). For one copy the Gaussian coefficient is
\begin{equation}
  \mathsf G_{1,t}(\one)=
         \min_{r\in\mathbb Z_{\ge0}}\{r+t h_d(r)\}.
 \label{eq:defect}
\end{equation}
Indeed a batch costs \(\min(1,t|J|)\).
With \(r\) full-price batches the fewest uncovered rows
is \(h_d(r)\), as we verify below. Uncovered rows may
be paid for separately at cost \(t\) apiece.
For \(n\) copies the per-copy minimum is instead over
\(r\in n^{-1}\mathbb Z_{\ge0}\), since a maximizing sublist
in the repeated deficiency can contain all copies of each
selected row.

To verify the partial partition assertion, give every row
all \(r\) blocks in the representative argument above.
For \(F\) their subspace sum has dimension \(r d(F)\).
Adjoin one common summand of dimension \(h_d(r)\) to
every subspace. The dimension condition now holds.
Projecting independent representatives off the common
summand leaves rank at least \(K-h_d(r)\). Expanding
a minor as before produces this many rows in \(r\)
independent batches. Counting on each \(F\) gives the
reverse bound.

\begin{corollary}[All cuts]\label{cor:complete}
Take one copy of each unordered nontrivial cut on \(m\ge3\)
sources at equal precision \(L\). Set \(d=m-1\) and
\(K=2^d-1=qd+s\), \(0<s<d\). Uniformly in the order,
\begin{align}
 B_\gamma&=\min\{Kt,K/d\}L+O(1),\notag\\
 B_\gamma^{\rm G}&=\min\{Kt,q+st,q+1\}L+O(1).
 \label{eq:all}
\end{align}
The leading coefficients differ exactly for
\(\gamma>1/m\). With \(n\) copies their difference per
copy vanishes when \(d\) divides \(n\).
\end{corollary}
\begin{proof}
The rows are all nonzero binary vectors of length \(d\),
ignoring the zero column. The rank count above gives
\[
 h_d(r)\le\max_{0\le j\le d}(2^j-1-rj)=(K-dr)_+
\]
by convexity in \(j\). The empty and full lists attain this
bound. Also \(R_d(\one)=R_b(\one)=K/d\). In \eqref{eq:LP}
the full set bounds the retained cost below by
\(\sum_i u_i/d\), and taking either all or no rates
attains the required minimum. The integer minimum in
\eqref{eq:defect} occurs at \(0,q\) or \(q+1\).
If \(d\) divided \(2^d-1\), then \(d\) would be odd and
its least prime factor \(p\) would have the order of two
modulo \(p\) dividing both \(d\) and \(p-1\). That order
would be one, an impossibility. Hence \(s>0\).
Allowing thresholds in \(n^{-1}\mathbb Z_{\ge0}\)
includes \(K/d\) when \(d\mid n\). This proves the copy
statement.
\end{proof}

\section{Local perturbations at fixed correlations}\label{sec:vari}
We now turn to Theorem~\ref{th:strict}. The order subscript
is omitted on \(B_\gamma\) when fixed.
\subsection{The product benchmark}
A pair of correlation zero can be dropped by data processing
and restored independently using fresh variables. At finite
order a minimizing Gaussian law must use this restoration. Indeed,
equality under projection, by the entropy chain rule or strict
Jensen applied to the likelihood ratio, forces the discarded
conditional law to equal the target conditional law.
In particular zero pairs play no role in the improvement test.

For one active pair and \(0<\gamma<\infty\) put
\begin{equation}\label{eq:s}
 v=\frac{1+\sqrt{1+4\gamma\beta\rho^2}}2,\quad
 s_0=\frac{v+\beta}{\gamma},\quad r_0=\frac{\gamma\rho}{v} .
\end{equation}
The independent centered normals of variance \(s_0\) minimize
over all product laws. To see this, let \(P_0\) denote this
product and let \(\Lambda_0\) have density proportional to
\((\dd G/\dd P_0)^\gamma\) against \(P_0\). Inverting the
two-dimensional precision gives the same two marginals
as \(P_0\), with correlation \(r_0\).
Here \(v>\max(1-\gamma,0)\) by \(\rho<1\),
so \(s_0>0\). For \(\gamma>1\), the power integral for any product \(Q\),
divided by that for \(P_0\), is
\(\E_{\Lambda_0}[(p_0/q)^\beta]\), using densities of the
absolutely continuous parts. A vanishing denominator on a
set of positive Lebesgue measure gives infinite cost.
Jensen for the logarithm gives a divergence excess at
least the sum of the marginal relative entropies from
\(P_0\) to \(Q\). At order one this sum is the exact excess.

For \(0<\gamma<1\), write \(u_i\) for the density of
the absolutely continuous part of each candidate marginal
relative to the corresponding reference normal. The ratio
of power integrals is
\(\E_{\Lambda_0} u_1^{1-\gamma}u_2^{1-\gamma}\).
The correlation \(r_0\) is at most \(\gamma/(1-\gamma)\)
because \(v\ge1-\gamma\) and \(\rho<1\). For the two
standardized tilted marginals the covariance matrix is thus
dominated by \(I/(1-\gamma)\). The Gaussian H\"older
inequality \cite[Th. 1]{CDP}, with both exponents
\(1/(1-\gamma)\), bounds the ratio by
\(\prod_i(\E_{\Lambda_0}u_i)^{1-\gamma}\le1\).
The negative denominator in \eqref{eq:obj} gives the desired
minimum. At infinity use the lower bounds at finite orders
tending to infinity. Then \(s_0\to1+\rho\) and the limiting
product attains the bound. Indeed each fixed lower order
bounds the limiting minimum from below by continuity at that
product and monotonicity. Let the fixed order increase to
infinity. Thus one active pair never incurs a Gaussian loss.

\subsection{A local second variation}\label{sec:variation}
At finite order, for a centered Gaussian law \(P\) with
covariance \(S\) and finite cost, define
\begin{equation}\label{eq:tilt}
 w=\frac{\dd\Lambda}{\dd P}
 =\frac{(\dd G/\dd P)^\gamma}{\int(\dd G/\dd P)^\gamma\,\dd P},
 \qquad \Lambda^{-1}=\gamma T^{-1}-\beta S^{-1}.
\end{equation}
We use \(\Lambda\) also for the positive definite tilted
covariance, and set \(\beta=0\) at order one.
Write \(O\) for the vector of outputs,
\(D=\nabla\ln w=(S^{-1}-\Lambda^{-1})O\), and
\begin{equation}\label{eq:matrix}
      \mathcal M=S^{-1}(\Lambda-S)S^{-1}.
\end{equation}
Suppose \(O\) is generated linearly by independent Gaussian
sources. Weight their law by \(w(O)\), and use
\(\E_\Lambda\) also for expectation on these inputs. For
a centered linear form \(h\) of the sources,
\begin{equation}\label{eq:regress}
 \E_\Lambda[D h]=\mathcal M\Cov_P(O,h),\qquad
 \E_P[\nabla^2 w]=\mathcal M .
\end{equation}
Indeed regress \(h\) on \(O\). The independent residual
keeps its original law under the tilt. For the second
identity add the constant log Hessian to the tilted score
covariance.

\begin{lemma}[A switch at a single source]\label{lem:variation}
Let \(P\) minimize over feasible Gaussian laws at finite order
and fix a linear realization by Gaussian sources.
Select two outputs indexed by \(a,b\) which can see the same
source. For \(i=a,b\) let \(h_i\) be a centered linear form
of the inputs available to output \(i\). If
\begin{equation}\label{eq:hess}
 \sum_{i,j\in\{a,b\}}\mathcal M_{ij}\E_\Lambda[h_i h_j]
       +2\E_\Lambda[D_a h_b]\,\E_\Lambda[D_b h_a]>0 ,
\end{equation}
then a single local Bernoulli switch gives a strictly better
law.
\end{lemma}

\begin{proof}
Let \(P_t\) change just the two outputs by \(t h_a,t h_b\).
A fresh Bernoulli variable at the common source realizes
\((1-u)P+u P_t\) by coordinating the two changes. The
one-sided derivative in \(u\) is
\begin{equation}\label{eq:variation}
 \left.\frac{\dd}{\dd u}D_\gamma(G\Vert(1-u)P+uP_t)
              \right|_{0+}=1-\E_{P_t} w .
\end{equation}
For any smooth Gaussian path from \(P\), its cost derivative
is likewise the negative derivative of the expectation of
the fixed \(w\). Both identities follow by differentiation
of the integral, or of its logarithmic integrand at order
one. The mixture derivative for \(0\le u\le1/2\) is dominated
in the integral by a constant times \(w(\dd P+\dd P_t)\).
For small \(t\) Gaussian integrability persists since the
tilted precision in \eqref{eq:tilt} is positive definite.
This also permits polynomial factors in derivatives along
the linear path.

Either output change separately is a two-sided Gaussian
variation. Thus \(\E_\Lambda[D_i h_i]=0\) for \(i=a,b\).
The first derivative of \(\E_{P_t} w\) at zero vanishes.
Its second derivative equals the left side of
\eqref{eq:hess}. The Gaussian fourth moment
has three pairings. Pairing the scores with each other
combines with the log Hessian as in \eqref{eq:regress},
the self pairings vanish, and the two cross pairings give
the last term. Hence \(\E_{P_t} w>1\) for small nonzero
\(t\). Fix such a \(t\) and take \(u>0\) small in
\eqref{eq:variation}.
\end{proof}

\section{Balanced designs}\label{sec:balanced}
\subsection{The stationary eigenspaces}
Take a finite order and retain only pairs with positive
correlations. Write \(S_{PP}\) for the covariance block of
the sum coordinates \(P_i^+\).
Fix a minimizer of \(B^{\rm R}\). Use
\eqref{eq:tilt}--\eqref{eq:matrix}. The derivative of
\(2D_\gamma\) with respect to \(S\) is \(-\mathcal M\), since
\[
 T^{1/2} \mathcal M T^{1/2}=-f'(X),\qquad
 f'(x)=\frac{\gamma(x-1)}{x(\gamma x-\beta)} .
\]
This also follows directly by differentiating the log
determinants, with their relative entropy limit. All
entries of \(\mathcal M\) vanish except for the off-diagonal pair
entries \(\mathcal M_{U_i V_i}=\mathcal M_{V_i U_i}=\mu_i\) by interior
stationarity under the linear constraints.

Use the sum and difference coordinates
\(P_i^+=(U_i+V_i)/\sqrt2,\ Z_i=(U_i-V_i)/\sqrt2\).
The target is diagonal with entries \(1+\rho_i,1-\rho_i\).
The matrix \(-f'(X)\) is diagonal with respective entries
\((1+\rho_i)\mu_i,-(1-\rho_i)\mu_i\).
It commutes with \(X\), which therefore preserves each
of its eigenspaces. A positive diagonal entry forces
the corresponding diagonal entry of \(X\) to be less
than one, a negative entry forces it to exceed one, and
a zero entry forces it to be one. This uses the spectral
theorem within each eigenspace.
If \(\mu_i\le0\), it follows that
\(S_{P_i^+ P_i^+}\ge1+\rho_i>1-\rho_i\ge S_{Z_i Z_i}\),
contradicting zero within-pair covariance. Thus all
\(\mu_i>0\).

On the sum coordinates all eigenvalues of \(X\) are below
one. There \(f'\) is strictly increasing, so \(X\) is a
scalar on each eigenspace of \(-f'(X)\) in this block.
The sum and difference blocks do not mix, as their signs
in \(-f'(X)\) differ. We have proved the following form of
every relaxed optimum, now including the zero pairs.
\begin{equation}\label{eq:form}
 \begin{aligned}
       S_{PP}&=\diag(a_i), & S_{PZ}&=0,\\
       S_{ZZ}&=C\succ0, & C_{ii}&=a_i .
 \end{aligned}
\end{equation}

\subsection{Realization and an improving switch}
Under \eqref{eq:balance} let source \(j\) generate an
independent Gaussian vector \(Y_j\) of covariance
\(\omega_j C\). Define
\[
 U_i=\sqrt2\sum_{j\in A_i} Y_{ji},\qquad
 V_i=-\sqrt2\sum_{j\notin A_i} Y_{ji}.
\]
Then \(Z=\sum_jY_j\) and \(P_i^+=\sum_j\sigma_i(j)Y_{ji}\).
Their covariance is \eqref{eq:form}. This proves equality
of the two Gaussian minima. Every feasible Gaussian optimum
is thus a relaxed optimum and admits this realization.

For two active pairs \(i,k\), choose sources
\(j_0,j_1,j_2\) of positive weight in the intersections
\(A_i\cap A_k,\ A_i\cap A_k^c,\ A_i^c\cap A_k\), respectively.
They exist by \eqref{eq:balance}. In a modified branch move
\(U_i,U_k\) by \(t h_i,t h_k\), where
\[
       h_i=-\sqrt2\,Y_{j_1 k},\qquad
       h_k=-\sqrt2\,Y_{j_2 i}.
\]
These are respectively the contributions to \(V_k,V_i\)
of the indicated sources and are available at the outputs
being moved.

Activate both changes by the same switch at source \(j_0\).
In \eqref{eq:hess} take the two coordinates \(U_i,U_k\).
The self pairings vanish by stationarity and
\(\mathcal M_{UU}=0\). By \eqref{eq:regress}, each cross
pairing is the opposite endpoint's multiplier times the
variance of its selected contribution. Thus the left side is
\[
             8\mu_i\mu_k\omega_{j_2}\omega_{j_1}a_i a_k>0.
\]
Lemma~\ref{lem:variation} proves the finite-order assertion
of Theorem~\ref{th:strict} for balanced designs.

\subsection{The endpoint at infinite order}
The relaxed problem now requires \(S=T+H\), \(H\succeq0\).
The within-pair entries of \(H\) must be \(-\rho_i\).
Each pair's two diagonal entries sum to at least \(2\rho_i\).
Hence
\[
 \det(I+T^{-1/2}HT^{-1/2})
   \ge 1+\tr(T^{-1}H)\ge 1+2\sum_i\frac{\rho_i}{1-\rho_i}.
\]
Equality holds for \(H=hh^\top\) with
\(h_{U_i}=\sqrt{\rho_i}\), \(h_{V_i}=-\sqrt{\rho_i}\).
This solution has form \eqref{eq:form}, so the same
realization under \eqref{eq:balance} proves
\begin{equation}\label{eq:infty}
 B_\infty^{\rm G}=B_\infty^{\rm R}
     =\tfrac12\ln\left(1+2\sum_i\rho_i/(1-\rho_i)\right)
                    .
\end{equation}

This proves the Gaussian equality at infinity. We defer
the uniform improvement on the maximum set to
Section~\ref{sec:peak}.

\section{Singleton cuts at finite order}\label{sec:tilt}
We prove the finite-order part of Theorem~\ref{th:strict}
for singleton cuts. After dropping inactive pairs let the
active singleton indices be \(1,\ldots,k\), \(2\le k\le m\),
with \(m\ge3\). Start with any \(0<\gamma<\infty\). The covariance relaxation may lose information here.
We must check \eqref{eq:hess} at a minimizer over the actual
Gaussian cone. A zero diagonal multiplier in the residual
coordinates permits an immediate improvement. When all three
multipliers in the three-source case are negative, their signs and kernel conditions
restrict the residual covariance enough to test every
possible obstruction. In this section
\(X\) denotes the normalized singleton inputs, \(D\) the
\(V\)-entries of the log score, and \(B,K\) are matrices.

\subsection{A realization valid up to the boundary}
For a positive definite Gaussian covariance allowed by
\eqref{eq:network}, generalized to these singleton indices, there is a centered realization
\begin{equation}\label{eq:representation}
 \begin{aligned}
       U&=\Sigma X,\qquad V=B X+W_0,\\
       \Cov(W_0)&=R=\sum_{i=1}^m R_i\succ0 .
 \end{aligned}
\end{equation}
Here \(X_i\) are independent standard normals at their
respective sources, \(\Sigma=\diag(\sigma_i)\) has positive
entries, \(B_{ii}=0\), and \(W_0\) is independent of \(X\).
Each \(R_i\succeq0\) is supported on the \(V\) indices visible at source \(i\),
namely \([k]\setminus\{i\}\), and is generated there.

To see this, use the covariance decomposition of
Section~\ref{sec:relax}. Take independent centered Gaussian
summands and regress the \(V\) part of source \(i\)'s summand
on \(X_i=U_i/\sigma_i\) for \(i\le k\). For a source
outside \([k]\) keep its entire contribution as a residual.
In either case the residual covariance is \(R_i\).
The converse follows by independent Gaussian sampling.
For a fixed minimizing law \(P\) write
\begin{equation}\label{eq:M}
       M=\mathcal M_{VV}=[S^{-1}(\Lambda-S)S^{-1}]_{VV}.
\end{equation}
Thus \(M=\E_P[\nabla^2_{VV}w]\) by \eqref{eq:regress}.

\subsection{Stationary identities}
In the coordinates \((X,W_0)\) of \eqref{eq:representation},
the candidate covariance is \(\diag(I,R)\). In the target,
\(X\) has covariance \(\Sigma^{-2}\), and the conditional
law of \(W_0\) given \(X\) has mean \(E X\), covariance
\(W=\diag(1-\rho_i^2)\), and
\(E=\diag(\rho_i)\Sigma-B\). In particular
\(E_{ii}\ne0\). Later we rescale the \(V\) rows, after
which \(W\) will still be positive diagonal. All equations
in these coordinates apply with that diagonal \(W\).

Write \(H=\Cov_\Lambda X\) and \(A=\Cov_\Lambda(D,X)\).
Then
\begin{align}
 H_{ii}&=1,\qquad A=\diag(a_i),\label{eq:diag}\\
 \Cov_\Lambda(W_0,X)&= R A,\qquad
 \Cov_\Lambda(W_0)=R+R M R .\label{eq:res}
\end{align}
Varying the variance of \(X_i\) in the generating law with
the maps fixed gives the first identity in \eqref{eq:diag}
by the density derivative \((X_i^2-1)/2\) at variance one.
Varying \(B_{ij}\) for \(j\ne i\) gives
\(\E_\Lambda[D_i X_j]=0\). For \eqref{eq:res}, the derivative
in \(V\) at fixed \(U\) is the derivative in \(W_0\) at
fixed \(X\). Thus \(\Cov_\Lambda(D,X)=R^{-1}\Cov_\Lambda(W_0,X)\)
by the log score, and \eqref{eq:M} gives the second identity.

For each \(i\), adding an independent Gaussian noise with
any covariance supported on the visible indices \(-i=[k]\setminus\{i\}\) is allowed at source \(i\).
The derivative of \(\E_{P_t}w\) in the size of this covariance
is half its trace pairing with \(M\), by Gaussian differentiation
or Taylor expansion in the added noise. Also we may decrease
any one summand \(R_i\) by a small fraction. Thus
\begin{equation}\label{eq:cone}
 M_{-i,-i}\preceq0,\qquad \tr(M R_i)=0,\qquad
 M_{-i,-i}(R_i)_{-i,-i}=0 .
\end{equation}
The last assertion follows by taking a positive semidefinite
square root in the zero trace identity.

\begin{lemma}\label{lem:reg}
Every \(a_i\ne0\). Define
\[
  K=R-(\beta/\gamma)W,\qquad D_0=\gamma\Sigma^2-\beta I,
        \qquad p=A H^{-1} A .
\]
Then \(K,D_0,p\) are positive definite and
\begin{align}
 E&=K A H^{-1},&
 H D_0 H&=H+\beta A K A,\label{eq:schur}\\
 p+\beta p K p&= A D_0 A .\label{eq:p}
\end{align}
For \(\beta>0\) we also have
\begin{equation}\label{eq:pM}
              p=M+(\gamma R^{-1}-K^{-1})/\beta.
\end{equation}
\end{lemma}

\begin{proof}
The lower-right precision block of the tilt is
\(L^{-1}=\gamma W^{-1}-\beta R^{-1}\succ0\), so \(K\succ0\).
Its cross block with \(X\) is \(-\gamma W^{-1}E\).
Matching conditional regressions gives
\(\gamma L W^{-1} E=R A H^{-1}\) and hence the first
part of \eqref{eq:schur}. Taking the Schur complement gives
\begin{align*}
 H^{-1}&=D_0+\gamma E^\top W^{-1} E
                  -\gamma^2 E^\top W^{-1}L W^{-1}E\\
       &=D_0-\beta H^{-1} A K A H^{-1}.
\end{align*}
Here \(K\) and \(W\) need not commute. The identity follows
by substituting \(E=K A H^{-1}\) and
\(\gamma L W^{-1}K=R\). This proves the second part of
\eqref{eq:schur} and \(D_0\succ0\) for \(\beta\ge0\).
For \(\beta<0\) positivity follows from the definition.
If \(a_i=0\), row \(i\)
of \(H D_0\) is row \(i\) of the identity. As \(D_0\)
is diagonal, \(H\) and \(H^{-1}\) isolate coordinate \(i\).
Then \(E_{ii}=0\), a contradiction. Multiplying the last
precision identity on both sides by \(A\) proves \eqref{eq:p}.

Finally \(L=R+R(M-p)R\) by conditioning in \eqref{eq:res}.
For \(\beta>0\), direct multiplication gives
\(R^{-1} L R^{-1}=(K^{-1}-R^{-1})/\beta\).
This yields \eqref{eq:pM}.
\end{proof}

\subsection{An unconstrained variance direction}
In the rest of the finite-order singleton proof use
\(i,j,k\) for distinct source indices, with \(j,k\) active.
In \eqref{eq:hess} move \(V_j,V_k\)
using a common switch at source \(i\).

\begin{proposition}\label{prop:easy}
If any \(M_{jj}=0\), a switch with positive
\eqref{eq:hess} exists.
\end{proposition}

\begin{proof}
All \(M_{jk}=0\) in this row by \eqref{eq:cone}. Take
\(h_j=b X_k,\ h_k=X_j\). The expression in
\eqref{eq:hess} becomes \(M_{kk}+2b a_j a_k\).
The two factors \(a_j,a_k\) are nonzero by
Lemma~\ref{lem:reg}. Choose the sign and magnitude of \(b\)
accordingly.
\end{proof}

If some source is outside the active singleton indices,
its visible block is the entire residual space. Then
\(M\preceq0\) and \(\tr(MR)=0\), so \(M=0\) by \(R\succ0\).
This proves part 2 at finite orders and also covers two
active pairs in \eqref{eq:network}. For the remaining
finite-order assertion take exactly three active singleton
cuts, \(m=3\) and \(1\le\gamma<\infty\).

\subsection{When every variance multiplier is nonzero}\label{sec:boundary}

For the remainder of the three-active-pair proof assume
that every \(M_{jj}<0\).
We scale each \(V_j\) by \(\sqrt{-M_{jj}}\), changing the
target and candidate together. This makes \(M_{jj}=-1\)
in the new coordinates, by the inverse transformation
of score entries. Keep the notation for the new matrices.
In particular \(W\) is now a positive diagonal matrix.
The local maps, the cost comparison and Lemma~\ref{lem:reg}
are invariant under this change of units.

Every \(R_i\) has rank at most one by \eqref{eq:cone}.
Since \(R\succ0\), all three have rank one and their
ranges span the space. Each off-diagonal entry \(M_{jk}\)
must have absolute value one, and \(R_i\) has range
spanned by \(e_j+M_{jk}e_k\). The three signs must have
product one, as is seen by taking the determinant of the
three spanning columns. By simultaneous sign changes of
\(U_j,V_j\) and the corresponding \(X_j\) we may assume
all three signs positive. With \(\mathbf 1=(1,1,1)^\top\)
we now have
\begin{equation}\label{eq:normal}
 \begin{aligned}
 M&=\one\one^\top-2I,\qquad R=C C^\top,\\
 C&=(\one\one^\top-I)\diag(c_i),\qquad c_i>0 .
 \end{aligned}
\end{equation}
We realize \(W_0=C Y\) with an independent standard normal
\(Y_i\) at each source, independent of \(X\). Thus
\(Z=(X,Y)\) is a vector of six independent normals under
\(P\), and is invertible from the outputs.
Denote its tilted covariance by \(\matQ\).

\subsection{Three matrix tests}
Let \(g_i\) be the column of covariances of \(Z\) with
\(D_i\) under the tilt. Its only nonzero entries are
\(a_i\) on \(X_i\) and \(2c_i\) on \(Y_i\), since
\(\Cov_\Lambda(Y,D)=C^\top M=2\diag(c_i)\)
by \eqref{eq:res} and the score formula. Write
\(F=(g_1,g_2,g_3)\) and set
\[
 \matP=F^\top\matQ^{-1}F,\qquad
 \eta_{jk}(B_*)=\sqrt{(B_*)_{jj}(B_*)_{kk}}-(B_*)_{jk}
\]
for a positive definite three-by-three matrix \(B_*\).

\begin{lemma}\label{lem:test}
If any \(\eta_{jk}(\matP)>1\), there is an improving switch.
Moreover
\begin{equation}\label{eq:bigP}
   \matP\succeq p,\qquad
   \matP=M+\gamma(W^{-1}-R^{-1}).
\end{equation}
\end{lemma}

\begin{proof}
For any linear form \(u^\top Z\), put its terms from
sources \(i,k\) in \(h_j\) and the negative of its terms
from \(j\) in \(h_k\). This achieves \(h_j-h_k=u^\top Z\)
with local inputs. By \eqref{eq:normal} the left side of
\eqref{eq:hess} is now
\[
     -u^\top(\matQ+g_jg_k^\top+g_kg_j^\top)u .
\]
Conjugating by \(\matQ^{-1/2}\) gives the identity plus
a symmetric rank-two term whose least eigenvalue on its
two-dimensional span is
\(\matP_{jk}-\sqrt{\matP_{jj}\matP_{kk}}\).
This follows by applying the term to the sum and difference
of the two unit vectors along the transformed columns. A
strictly negative eigenvalue of the full matrix proves the
test.

Projecting a Gaussian linear regression onto just \(X\)
gives \(F^\top\matQ^{-1}F\succeq A H^{-1}A\).
Equivalently, in the variational formula for the inverse
quadratic form, restrict the coefficients of \(Y\) to zero.
For the identity in \eqref{eq:bigP}, \(D\) is linear in
the invertible vector \(Z\), so \(\matP=\Cov_\Lambda(D)\).
Subtract the constant log Hessian from \(M\).
In the \(V\) block this Hessian equals
\(\gamma(R^{-1}-W^{-1})\), proving the identity.
\end{proof}

For either sign, the function
\[
       B_*\mapsto\sqrt{(B_*)_{jj}(B_*)_{kk}}\pm (B_*)_{jk}
\]
is monotone in the positive semidefinite order on positive
definite matrices. It is half the infimum of the quadratic
form on \(v e_j\pm v^{-1} e_k\) over \(v>0\).
Thus failure of all three tests implies
\begin{equation}\label{eq:failure}
          \eta_{jk}(p)\le\eta_{jk}(\matP)\le1
                          \qquad (j\ne k).
\end{equation}

\subsection{Two negative conditional covariances}
We record a simple fact about dimension three. If a positive
definite three-by-three matrix has strictly positive off-diagonal
entries, its inverse has at most one nonnegative off-diagonal
entry among the three unordered pairs. Indeed, nonnegativity
at \(12\) and \(13\) would require
\(B_{13}B_{23}\ge B_{12}B_{33}\) and
\(B_{12}B_{23}\ge B_{13}B_{22}\) by cofactors. Multiplying
contradicts a positive principal minor.

The conditional covariance of \(Y\) given \(X\) under
the tilt has the two descriptions
\begin{equation}\label{eq:Y}
 S_c=I+C^\top(M-p)C
       =(\gamma C^\top W^{-1} C-\beta I)^{-1}.
\end{equation}
These follow respectively from \eqref{eq:res} by conditioning,
and from the precision in the proof of Lemma~\ref{lem:reg}.
The precision in \eqref{eq:Y} has positive off-diagonal
entries. Hence at least two of the three off-diagonal
entries of \(S_c\) are strictly negative. Put
\(s_p=p_{12}+p_{13}+p_{23}\). For distinct \(i,j,k\),
\begin{equation}\label{eq:sign}
         (S_c)_{ij}=c_i c_j(2-p_{kk}-s_p).
\end{equation}
Consequently at least two of the three numbers
\(p_{kk}+s_p\) exceed two.

In particular if all off-diagonal entries of \(p\) are
nonpositive, at least two diagonal entries exceed two,
contradicting \eqref{eq:failure}. For \(\gamma=1\) the
tilt is the original target with independent singleton
coordinates. Thus \(H=I\) by \eqref{eq:diag}, and \(p\)
is diagonal. This proves
the three-active-pair case at relative entropy. The rest of the
proof treats \(\beta>0\).

\subsection{The remaining sign pattern}\label{sec:contradiction}

Assume \(\beta>0\) and suppose all three tests fail.
We prove a contradiction. We first locate the only
possible positive off-diagonal entry of \(p\).
An upper bound from the switch tests will then force the
same conditional covariance to be both nonnegative and
strictly negative.

\begin{lemma}\label{lem:inverse}
If \(p_{ij}>0\), then \((K^{-1})_{ij}>0\).
After relabeling we therefore have
\begin{gather*}
     p_{12}>0,\qquad p_{13}<0,\quad p_{23}<0,\\
     (K^{-1})_{12}>0,\quad (K^{-1})_{13},(K^{-1})_{23}<0 .
\end{gather*}
\end{lemma}

\begin{proof}
Write \(D_*=A D_0 A\succ0\), a diagonal matrix. Conjugating
\eqref{eq:p} by \(D_*^{-1/2}\) gives \(Y_*+Y_* Z_* Y_*=I\)
with \(Y_*=D_*^{-1/2}pD_*^{-1/2}\) and
\(Z_*=\beta D_*^{1/2}K D_*^{1/2}\).
Then \(Z_*=Y_*^{-2}-Y_*^{-1}\), so the matrices commute
and
\begin{align*}
  Y_*&=f(Z_*),\qquad f(x)=\frac{2}{1+\sqrt{1+4x}}\\
     &\hspace{35pt}=\frac1{2\pi}\int_0^4\frac{\sqrt{(4-t)/t}}{1+tx}\,\dd t .
\end{align*}
For the integral substitute \(t=4\sin^2 v\) and then
use \(\tan v\) in the integral of
\(1/(1+4x\sin^2v)\) over \((0,\pi/2)\).
The scalar identity applies to the matrix by diagonalization.

All off-diagonal entries of \(K\) and \(Z_*\) are strictly
positive. If \((K^{-1})_{12}\le0\), then
\((Z_*)_{13}(Z_*)_{23}\le (Z_*)_{12}(Z_*)_{33}\).
Adding the identity in \(I+t Z_*\) makes the inverse
entry at \(12\) strictly negative for every \(t>0\),
by the cofactor formula. The integral then gives \(p_{12}<0\).
The same argument holds for each pair. The observation
preceding \eqref{eq:Y} applies to \(K\). Since at least one
entry of \(p\) must be positive, this proves the signs.
\end{proof}

\subsection{An upper bound on the positive entry}
Put
\begin{align*}
 t_i&=\frac{\gamma}{4c_i^2},& b&=t_1+t_2-t_3,\\
 x&=t_1+t_3-t_2,& y&=t_2+t_3-t_1,\\
 T_*&=t_1+t_2+t_3=b+x+y .
\end{align*}
By \(C^{-1}=\frac12\diag(1/c_i)M\), the matrix \(\gamma R^{-1}\)
has all diagonal entries \(T_*\) and off-diagonals
\(-b,-x,-y\) in positions \(12,13,23\) respectively.
Write \(z_i=\matP_{ii}>0\) and \(u_i=\gamma/W_{ii}\).
By \eqref{eq:bigP},
\begin{equation}\label{eq:entries}
 \begin{aligned}
 \matP_{12}&=1+b,& \matP_{13}&=1+x,\\
 \matP_{23}&=1+y,& u_i&=z_i+1+T_*.
 \end{aligned}
\end{equation}
Let \(s=p_{12}\) and \(P_*=\sqrt{p_{11}p_{22}}\).
Since \(s_p=s+p_{13}+p_{23}<s\) and at least two
\(p_{kk}+s_p>2\), we claim
\begin{equation}\label{eq:sum}
                       P_*+s>2 .
\end{equation}
If the two indices are \(1,2\), this is immediate.
Otherwise \(p_{33}+s_p>2\), and one of the first two
diagonal entries, say \(p_{11}\), also exceeds \(2-s_p\).
The inequality \(\eta_{13}(p)\le1\) gives
\(\sqrt{p_{11}p_{33}}<1\), so \(s>1\).
Then \(P_*>s>1\) by a positive principal minor.
This proves \eqref{eq:sum} in both cases.

By monotonicity for the plus sign and \eqref{eq:failure},
\[
    2<P_*+s\le\sqrt{z_1 z_2}+\matP_{12}\le 3+2b.
\]
In particular \(b>-1/2\).
The identities \eqref{eq:pM} now give
\begin{equation}\label{eq:bounds}
               0<s<3/2,\qquad x>\gamma,\qquad y>\gamma .
\end{equation}
We give the details because the order of the inequalities
matters near a singular residual covariance.

If \(b\ge0\), then
\(s=1+(-b-(K^{-1})_{12})/\beta<1\).
For the other entries, eliminating coordinate 2 in the
inverse and using the signs of Lemma~\ref{lem:inverse} gives
\begin{align*}
 -(K^{-1})_{13}
   &>\frac{K_{13}}{K_{11}K_{33}-K_{13}^2}
     \ \ge\ \frac{R_{13}}{R_{11}R_{33}-R_{13}^2}\\
   &=\frac{(x+b)(x+y)}{\gamma T_*}\ \ge\ \frac{x}{\gamma}.
\end{align*}
For the first inequality the difference between
\((K^{-1})_{13}\) and the \(13\) entry of the inverse of
the principal \(13\) block is
\((K^{-1})_{12}(K^{-1})_{23}/(K^{-1})_{22}<0\).
The second uses the unchanged off-diagonal and decreased
diagonal when passing from \(R\) to \(K\).
For the last inequality, \(y>\beta>0\) already follows from
\(p_{23}=1+(-y-(K^{-1})_{23})/\beta<0\).
The numerator minus \(xT_*\) is \(by\).
The same argument with \(1,2\) exchanged applies to \(23\).

If \(b<0\), conjugate \(R^{-1}\) by \(\diag(1,1,-1)\).
All entries are then positive, since \(x,y>\beta\) by the
same sign argument. In this sign convention the convergent
series
\[
 K^{-1}=\sum_{n=0}^\infty
       \big((\beta/\gamma)R^{-1} W\big)^n R^{-1}
\]
has nonnegative entries in every term. Convergence follows
from \(R-(\beta/\gamma)W\succ0\) by symmetric conjugation.
In the original signs, \((K^{-1})_{12}\ge-b/\gamma\),
\(-(K^{-1})_{13}\ge x/\gamma\) and
\(-(K^{-1})_{23}\ge y/\gamma\).
Hence \(s\le1-b/\gamma<3/2\).

In either case \(0>p_{13}\ge1-x/\gamma\) and
\(0>p_{23}\ge1-y/\gamma\) by \eqref{eq:pM}.
This proves \eqref{eq:bounds}.

\subsection{Incompatible signs for the conditional covariance}
We first show that \((S_c)_{12}\ge0\).
If it were negative, \eqref{eq:sign} would give
\[
        p_{33}+s-v-w_*>2,\qquad
                 v=-p_{13}>0,\quad w_*=-p_{23}>0.
\]
Since at least two of the corresponding three inequalities
hold, the reasoning for \eqref{eq:sum} gives \(1<s<3/2\).
Both \(p_{11}p_{33}\) and \(p_{22}p_{33}\) are less
than one by \eqref{eq:failure}. Therefore
\[
  2-s<p_{33}<1/P_*<1/s,\qquad
        v+w_*<s+s^{-1}-2<1/6 .
\]
Each of \(p_{11},p_{22}\) is less than \(1/(2-s)<2\)
and greater than \(s^2(2-s)>1\), using \(p_{11}p_{22}>s^2\)
and \(1<s<3/2\). Positivity of the entries of \(K\) now yields
\[
 (p K p)_{12}\ \ge\
     K_{11}+2K_{12}+K_{22}
            -2(v+w_*)(K_{13}+K_{23})\ >0 .
\]
Indeed \(K_{33}\le R_{33}=K_{13}+K_{23}\), and evaluation
of the positive quadratic form of \(K\) on \((1,1,-1)\)
gives \(K_{11}+2K_{12}+K_{22}>K_{13}+K_{23}\).
This contradicts \(s+\beta(p K p)_{12}=0\) from
\eqref{eq:p}. Hence \((S_c)_{12}\ge0\).

For the opposite sign use the precision matrix in
\eqref{eq:Y}. Its \(12,13,23\) entries are respectively
\(c_1c_2u_3,c_1c_3u_2,c_2c_3u_1\), and the \(33\) entry
is \(c_3^2(u_1+u_2)-\beta\). The cofactor for the inverse
has the sign of
\[
 c_1c_2\{c_3^2 u_1u_2-u_3[c_3^2(u_1+u_2)-\beta]\}.
\]
Dividing by \(c_1c_2 c_3^2u_3>0\) gives
\begin{equation}\label{eq:cond}
 (S_c)_{12}<0
   \quad\Longleftrightarrow\quad
   u_1+u_2-\frac{u_1u_2}{u_3}>\frac{\beta}{c_3^2}.
\end{equation}
Put \(h=x+y\), \(a=b+2\). By \eqref{eq:entries},
\(u_i=a+h-1+z_i\). We have
\(\sqrt{z_1z_2}\le a\) by \eqref{eq:failure}. The positive
principal minors of \(\matP\) also give
\(\sqrt{z_1z_3}>1+x\) and \(\sqrt{z_2z_3}>1+y\).
Keeping both of these constraints yields
\begin{align*}
 &u_3(u_1+u_2-2h+2)-u_1u_2\\
 &\quad=a^2-z_1z_2-(h-1)^2+(2a+z_1+z_2)z_3\\
 &\quad\ge(\sqrt{z_1z_3}+\sqrt{z_2z_3})^2-(h-1)^2\\
 &\quad>(h+2)^2-(h-1)^2=6h+3>0.
\end{align*}
Since \(h>2\gamma\) by \eqref{eq:bounds} and
\(h=2t_3=\gamma/(2c_3^2)\),
\[
         2h-2>2h(1-1/\gamma)=\beta/c_3^2 .
\]
Thus \eqref{eq:cond} forces \((S_c)_{12}<0\), the promised
contradiction. This rules out joint failure of the tests
and proves the assertion for three active pairs.
\hfill\(\square\)

\section{Maximum divergence and local changes}\label{sec:peak}
We first prove the maximum-divergence assertion for singleton
cuts, one at each of \(k\ge2\) active sources, out of \(m\ge3\)
sources. Extra sources, if present, can be used by every
\(V_i\). Keep the Gaussian representation
\eqref{eq:representation}, with \(k\) coordinates. Write \(Z=V-BX\)
for its residual, and \(J_l\) for the indices of the complementary
outputs that observe source \(l\). Thus \(J_l=[k]\setminus\{l\}\)
if \(l\le k\), and \(J_l=[k]\) otherwise. In these coordinates
the candidate density \(p\) has covariance
\(S=\diag(I,R)\) with \(R=\sum_l R_l\succ0\) and each \(R_l\)
supported on \(J_l\). Write \(T\) for the target covariance in
the same coordinates. We prove a stronger assertion than strictness
of the infima. Every such centered Gaussian proposal of finite
maximum divergence admits an improvement.

\subsection{A probability supported on the maximizers}
Finiteness requires \(S\succeq T\). The ratio of target density
to \(p\) is its maximum times \(\exp(-x^\top(T^{-1}-S^{-1})x/2)\).
Its maximizing subspace is
\begin{equation}
 \mathcal E=\{x:(S-T)S^{-1}x=0\}.
 \label{eq:peakspace}
\end{equation}
A branch is a change to the maps of some outputs that observe a
single common source. Each changed map can still use all its usual
inputs. We consider branches with continuous density ratios
\(r=p_{\rm branch}/p\).

Suppose no feasible law improves the maximum divergence. There
is then a probability \(\nu\) on \(\mathcal E\), having a finite
moment of \(\exp(c\|x\|^2)\) for some \(c>0\), such that
\begin{equation}
                    \int r\,\dd\nu\le1
             \qquad\text{for every branch.}
 \label{eq:dualpeak}
\end{equation}
Here and below output coordinates may be changed by a fixed
invertible linear map for purposes of calculating density ratios.

We give the separation argument because the ambient space is
unbounded and the proposal family need not be convex. A finite
nonnegative combination \(\sum_s b_s(r_s-1)\) cannot have
strictly positive infimum on \(\mathcal E\). Indeed, add with
sufficiently small positive weights the branches that add an
independent standard Gaussian to each of the original outputs,
one at a time. Their ratios have the form
\(c_j\exp(c'_j(\ell_j^\top x)^2)\) for positive constants and
linear forms spanning the dual space, by rank-one inversion.
The enlarged sum tends to infinity at infinity. Its strict lower
bound persists, possibly diminished, on a fixed neighborhood of
\(\mathcal E\). Use independent switches of probabilities \(u b_s\)
at the respective sources and a fixed local priority rule for
conflicts. The zero- and one-switch events contribute at least
\[
  (1-u\textstyle\sum_s b_s)(1+u\textstyle\sum_s b_s r_s)
\]
to the density relative to \(p\). This lower bound exceeds one
by a uniform positive amount in that neighborhood for sufficiently
small \(u>0\). Off it the old ratio is uniformly below its
maximum, so the zero-switch event alone suffices. This contradicts
the assumption.

For any finite tests and any \(\eta>0\), the convex hull of the
vectors \((r_s(x)-1)_s\), \(x\in\mathcal E\), must meet the open
orthant whose coordinates are less than \(\eta\). Otherwise
separation gives the prohibited nonnegative combination with
positive infimum. Include the variance tests above. For
\(0<\eta<1\), the resulting finitely supported probabilities
have a uniform exponential square moment, by equivalence of norms.
The set of probabilities on \(\mathcal E\) with this moment bound
is weakly compact by tightness and lower semicontinuity. The
inequalities for nonnegative continuous ratios with upper bound
\(1+\eta\) are closed there. The finite intersection property,
including all \(\eta\downarrow0\), proves \eqref{eq:dualpeak}.
Reflection of every input and output gives the reflected tests
in our centered linear realization. Hence we may symmetrize \(\nu\).

\subsection{The graph of the maximizing subspace}
Set \(D=R^{-1}Z\) and use expectations under \(\nu\). The first
variations of \eqref{eq:dualpeak} give
\begin{align}
  \E_\nu X_i^2&=1,\qquad
  \E_\nu[D X^\top]=A=\diag(a_i),\label{eq:statpeak}\\
  M&=\E_\nu[D D^\top]-R^{-1},\notag\\
  M_{J_l,J_l}&\preceq0,\qquad \tr(MR_l)=0.
  \label{eq:conepk}
\end{align}
To get these tests, vary the variance of \(X_i\) in its source
with the maps fixed, add \(t X_j\) to \(V_i\) for \(j\ne i\),
add independent noise on \(J_l\), and decrease the covariance
of the residual from source \(l\) by a small fraction. The
covariance derivative in direction \(F\) on the residual is
\((D^\top F D-\tr(R^{-1}F))/2\) at the unperturbed law.
The moment bound justifies differentiation under the integral
since small Gaussian changes have ratios and derivatives bounded
by a polynomial times \(\exp(c\|x\|^2/2)\). Negative semidefiniteness
and zero trace imply
\(M_{J_l,J_l}(R_l)_{J_l,J_l}=0\), so
\begin{equation}
                       (RM)_{ii}=0 \quad (1\le i\le k).
 \label{eq:rmzero}
\end{equation}

Under the target, \(X\) has covariance \(\Sigma^{-2}\) and
\(Z\) has conditional mean \(E X\), where
\(E=\diag(\rho_i)\Sigma-B\). The upper-left block of \(S-T\)
is positive definite. It is diagonal and nonnegative. A zero
diagonal entry would force the whole corresponding row of
\(S-T\) to vanish, contradicting \(E_{ii}\ne0\). The first
block of \eqref{eq:peakspace} therefore gives
\begin{equation}
       X=(\Sigma^2-I)^{-1}E^\top D
                 \qquad\text{on }\mathcal E.
 \label{eq:xd}
\end{equation}
If \(a_i=0\), then \(X_i\) is orthogonal to every component of
\(D\) by \eqref{eq:statpeak}. This contradicts \eqref{eq:xd}
and \(\E_\nu X_i^2=1\). Thus \(A\) is invertible, and the
cross moment in \eqref{eq:statpeak} implies that
\(\Gamma=\E_\nu[D D^\top]\) is positive definite. Taking
cross moments of \eqref{eq:xd} gives \(X=A\Gamma^{-1}D\).
Consequently
\begin{equation}
          Z=(I+RM)A^{-1}X
                 \qquad\text{on }\mathcal E.
 \label{eq:zx}
\end{equation}
In particular \(X\) also has nonsingular second moment.
Each \(V_i\) can calculate \(Z_i\) and \(X_{-i}\) locally.
By \eqref{eq:rmzero} the linear combination
\begin{equation}
  \widehat X_i
       =a_i\bigg(Z_i-\sum_{j\ne i}(RM)_{ij}X_j/a_j\bigg)
 \label{eq:xhat}
\end{equation}
is exactly \(X_i\) on the maximizing subspace. Outside the
subspace it remains a valid local statistic.

\subsection{Local variations force a Gaussian law}
For a smooth compactly supported function \(f\) of \(k\)
variables, change \(V_i\) by \(t f(X_{-i},\widehat X_i)\),
inserting \(\widehat X_i\) in position \(i\).
At fixed \(X\) this is a change of the single coordinate \(Z_i\)
with Jacobian \(1+t a_i\partial_i f\). It is a global
diffeomorphism for small \(|t|\). Its inverse displacement is
bounded by \(|t|\|f\|_\infty\), so the density-ratio derivative
is integrable under \(\nu\) by the moment bound. The two signs
of the variation in \eqref{eq:dualpeak} imply
\begin{equation}
          \E_\nu[D_i f(X)]=a_i \E_\nu[\partial_i f(X)] .
 \label{eq:stein}
\end{equation}
Put \(H=\E_\nu[XX^\top]=A\Gamma^{-1}A\). By \eqref{eq:xd}
we have \(D=AH^{-1}X\) on \(\mathcal E\). Thus
\(\E_\nu[X f(X)]=H\E_\nu[\nabla f(X)]\). Applying this identity
to the real and imaginary parts of the complex exponential,
using smooth cutoffs and dominated convergence, gives
\(\nabla\varphi(t)=-Ht\varphi(t)\) for the characteristic
function of \(X\). Since \(\varphi(0)=1\), \(X\) is centered
Gaussian. The pair \((X,Z)\) under \(\nu\) is therefore a
possibly singular Gaussian vector.

\subsection{A contradictory second variation}
Fix \(J=J_l\). For \(i\in J\), let \(h_i\) be a linear form in
\(Z_i,X_{-i}\). Change \(V_i\) by \(t h_i\) simultaneously.
Define
\[
  G_{ij}=\E_\nu[D_i h_j]-\partial_{Z_i} h_j
                \qquad(i,j\in J).
\]
The diagonal vanishes by the first variation. The second derivative
of the expected density ratio at zero is
\begin{equation}
   \sum_{i,j\in J} M_{ij}\E_\nu[h_i h_j]
        +\sum_{i,j\in J}G_{ij}G_{ji}.
 \label{eq:secpeak}
\end{equation}
To verify this directly, the second derivative of the transported
density at zero is
\[
  \sum_{i,j}\partial_{Z_i}\partial_{Z_j}(p h_i h_j),
\]
as follows by testing against smooth functions and integrating
by parts. Dividing by \(p\) and using Gaussian fourth moments
gives the first sum, the second sum and \((\tr G)^2=0\).
In detail, for one pair of terms the derivative divided
by \(p\) has expectation
\[
 M_{ij}\E_\nu[h_i h_j]+G_{ii}G_{jj}+G_{ij}G_{ji}.
\]
This follows by expanding both spatial derivatives, using
\(\partial_{Z_i}p=-D_i p\), and pairing the four Gaussian
linear factors in \(D_iD_j h_i h_j\). This computation
needs no density for \(\nu\).

If some \(M_{ii}=0\), take \(j\ne i\) and a source visible
to \(V_i,V_j\), possible since \(m\ge3\). Set \(h_i=bX_j\)
and \(h_j=X_i\), with all other changes zero. The expression
in \eqref{eq:secpeak} is \(M_{jj}+2b a_i a_j\), positive for
a suitable \(b\). Here \(M_{ij}=0\) by the principal block
condition. Otherwise all diagonal entries are negative. Choose
\(l\) with \(R_l\ne0\), and take \(0\ne r\) in its range.
It is supported on \(J_l\) and killed there by \(M_{J_l,J_l}\).
At least two entries of \(r\) are nonzero because the diagonal
is strictly negative. For a vector \(v\) supported on two such
indices let
\[
       h_i=r_i\bigg(v_i\widehat X_i+\sum_{j\ne i}v_j X_j\bigg),
                        \qquad i\in J_l .
\]
On \(\mathcal E\) these changes are all \(r_i v^\top X\).
The first sum in \eqref{eq:secpeak} vanishes. For \(i\ne j\),
\(G_{ij}=a_i r_j v_i\), since \(h_j\) does not use \(Z_i\).
Choose the two nonzero entries of \(v\) so that \(a_i r_i v_i=1\)
at both. The second sum equals two. In either case a positive
second derivative contradicts \eqref{eq:dualpeak}. This proves
strict improvement at maximum divergence.

\subsection{The maximizing hyperplane for balanced cuts}
\label{sec:endpoint}
Retain only active pairs. The probability construction
leading to \eqref{eq:dualpeak} used only a centered linear
Gaussian realization, a quadratic log likelihood ratio and
the availability of local switches and private variance
increases. It therefore applies to the balanced realization
as well.

Suppose at least two pairs are active. Let \(p\) be the density
of the centered law of covariance \(S=T+hh^\top\) from
\eqref{eq:infty}. Use its realization from \eqref{eq:form}.
Put \(n=S^{-1}h\). Every entry of \(n\) is nonzero, since
\(n=T^{-1}h/(1+h^\top T^{-1}h)\) and each pair of \(h\)
has opposite nonzero entries. The target density divided
by \(p\) is a constant times \(\exp(-c(n^\top x)^2)\)
for \(c>0\), by rank-one inversion. Its maximum set is
the hyperplane \(E=\{x:n^\top x=0\}\).

Call a set of outputs a clique if some common source of
positive weight is available to all of them. Suppose there
is no improving feasible law. Take \(\nu\) from
\eqref{eq:dualpeak} on \(E\), with exponential square
moment at parameter \(c'>0\).
Define symmetric tensors \(H_j(x)\) by differentiating
the following mean-shift ratio to order \(j\) at \(z=0\),
\[
 p(x-z)/p(x)=
    \exp(z^\top S^{-1}x-z^\top S^{-1}z/2).
\]
Write \(M_*=\E_\nu H_2\), \(Q_*=\E_\nu H_4\).
The exponential moment justifies Taylor expansion under the
integral for sufficiently small mean and covariance changes.
We use \(M_*:D=\sum_{ij}(M_*)_{ij}D_{ij}\) and
\(Q_*[D,F]=\sum_{ijkl}(Q_*)_{ijkl}D_{ij}F_{kl}\).

It suffices to use finitely many vectors \(v\), as specified
below. For \(v\) supported on a clique, both covariance
changes \(\pm t vv^\top\) are possible. The source's own
Gaussian contribution is positive definite on all its
outputs by \eqref{eq:form} and positive weight. It can
change its covariance in either direction. The derivative
of the Gaussian density in a covariance direction \(D\)
equals half its mean Hessian contracted with \(D\), by
direct differentiation. The first derivatives thus give
\(M_*:vv^\top=0\). Averaging the two tests cancels odd
terms and gives \(Q_*[vv^\top,vv^\top]\le0\) from the
coefficient \(1/8\) at order two.
Now average the tests with means \(\pm t v\) and covariance
\(S-t^2 vv^\top\). The order-two terms cancel identically,
and the fourth coefficient is
\[
     -H_4(x)[vv^\top,vv^\top]/12
\]
because \(1/24-1/4+1/8=-1/12\).
Hence \(Q_*[vv^\top,vv^\top]=0\). Testing the finite grid
of entries \(0,1,2,3,4\) on each clique suffices by
polynomial interpolation. Thus \(M_*\) and \(Q_*\) vanish
on all entries supported inside a clique. In particular
\(M_*\) can have nonzero entries only between opposite
endpoints of one split, by \eqref{eq:balance}.

\subsection{Mixed tests and a contradiction}
Call a diagonal or an unordered pair of coordinates in a
clique an allowed entry. Let \(D_e\) be the elementary
symmetric matrix at this entry, with one on a diagonal
or one half in each off-diagonal position.
For any two allowed entries \(e,f\), each touching a single
common clique \(J\), we can realize both first-order
changes \(D_e\pm D_f\) in a branch at \(J\).
For an entry \(uv\) with \(u\in J\), choose a positive-weight
source shared by \(u,v\). Its output contributions have a
positive definite covariance on its outputs. A linear
combination of them therefore has covariance one with
output \(v\) and zero with all others. Add half of that
combination times the step size to \(u\). This also works
for \(u=v\). Superpose the changes for both entries.
The covariance path is \(S+tD+t^2 F\), with \(D=D_e\pm D_f\)
and \(F\) supported on \(J\). Averaging opposite steps
gives
\[
                \tfrac12 M_*:F+\tfrac18 Q_*[D,D]\le0 .
\]
The first term vanishes. Also both pure fourth terms vanish
by the clique tests. The two signs thus force
\(Q_*[D_e,D_f]=0\).

Let \(i,\bar i\) be the endpoints of one active pair, and
\(k\) an endpoint of a different active pair.
Then \((Q_*)_{i\bar i k l}=0\) for every \(l\).
If \(l\) is outside the first pair, use entries \(ik\)
and \(\bar i l\), touching a clique through \(k,\bar i\).
If \(l=i\), use \(ii,\bar i k\), touching a clique through
\(i,k\). The case \(l=\bar i\) follows by exchanging sides.

Finally on \(E\) the \(h\)-directional derivative in \(z\)
of the mean-shift ratio is \(-n^\top z\) times that ratio.
Differentiate once and three times at zero and average under \(\nu\). This gives
\[
 h_{\bar i}(M_*)_{i\bar i}=-n_i,\qquad
 0=\sum_l h_l(Q_*)_{i\bar i k l}
                     =-n_k(M_*)_{i\bar i}.
\]
Since \(h_{\bar i},n_i,n_k\) are nonzero, the two identities
contradict each other. This completes the proof of
Theorem~\ref{th:strict} at infinity.\qed

\section{A quantitative comparison at order two}\label{sec:half}
\subsection{The exact Gaussian benchmark at one half}

We next set \(K=3\) and return to the singleton cuts in
\eqref{eq:network}. Put \(r=r_0\) from \eqref{eq:s}. Use the three-fold
product \(P_0\) of the independent references in
\eqref{eq:s}, and rescale every output by \(1/\sqrt{s_0}\).
In these units \(P_0\) is standard normal in six dimensions,
and its tilt \(\Lambda_0\) consists of independent normal
pairs of unit variances and correlation \(r\).
For \(\gamma>1\) write \(\mathcal J(P)=
\exp(\beta D_\gamma(G\Vert P))\). Then
\begin{equation}\label{eq:base}
 \mathcal J(P_0)=C_\gamma^3,\qquad
 C_\gamma=\frac{s_0^\gamma}
    {(1-\rho^2)^{\beta/2}\sqrt{v^2-\beta^2\rho^2}} .
\end{equation}
This is the normal integral in two dimensions.

\begin{proposition}\label{prop:gaussian}
For \(\gamma=2\) and \(0<\rho\le1/2\) the Gaussian
minimum of the \emph{power integral} equals \(C_2^3\). In particular
at \(\rho=1/2\) it lies in
\((2.05433977757443,\,2.05433977757444)\).
\end{proposition}

\begin{proof}
We derive a lower bound for any \(\gamma>1\).
Set
\begin{gather*}
 e=1-r^2,\quad \alpha=\beta e,\quad c=1+\alpha,\quad k=r^2/c,\\
 f(x)=\frac\gamma\beta\ln\frac{x+\alpha}{c}-\frac1\beta\ln x .
\end{gather*}
Here \(e\) denotes the conditional variance and \(f\)
is local to this proof. 
Consider a centered, nonsingular Gaussian competitor \(P\)
with \(V\mid U\) of mean \(B_* U\) and covariance \(R_*\).
The singleton outputs are independent, and \(V_i\) is
independent of \(U_i\), so \((B_*)_{ii}=0\).
Drop all other constraints on \(R_*\).
Let \(J_*=c R_*-\alpha I\).
The relative power integral is
\(\mathcal J(P)/\mathcal J(P_0)
=\E_{\Lambda_0}[(\dd P_0/\dd P)^\beta]\).
Put \(D_* = J_*^{-1/2}(rI-cB_*)\).
Condition on \(U\). For the quotient of conditional
densities raised to \(\beta\), direct integration gives
\begin{equation}\label{eq:conditional}
  \frac{(\det R_*)^{\gamma/2}}{\sqrt{\det J_*}}
  \exp\left\{\frac{\beta}{2c}
  \left(\|D_* U\|^2-r^2\|U\|^2\right)\right\}.
\end{equation}
Finiteness requires \(J_*\succ0\). One way to check
\eqref{eq:conditional} is to absorb the factor
\(\exp(-\beta\|V\|^2/2)\) into the conditional normal
with mean \(r U\) and covariance \(e I\), giving mean
\(r U/c\) and covariance \(e I/c\) before the remaining
quadratic integral.

Apply Jensen's inequality to the logarithm after this
integration. The contribution of the \(U\) density ratio
is a nonnegative relative entropy, since \(U\) is standard
normal under \(\Lambda_0\). For column \(a_i\) of
\(rI-cB_*\), Cauchy--Schwarz gives
\(a_i^\top J_*^{-1}a_i\ge r^2/(J_*)_{ii}\).
Also \(\sum_i1/(J_*)_{ii}\ge9/\tr J_*\).
Writing \(x_i>0\) for the eigenvalues of \(J_*\) and
\(\bar x=\sum_i x_i/3\), we obtain
\begin{equation}\label{eq:scalar}
  2\big(D_\gamma(G\Vert P)-D_\gamma(G\Vert P_0)\big)
    \ \ge\ \sum_{i=1}^3 f(x_i)+3k(1/\bar x-1).
\end{equation}

The right side has a global minimum in the open positive
orthant because \(f\) diverges at zero and at infinity.
At any minimum
\[
    f'(x_i)=\frac{x_i-e}{x_i(x_i+\alpha)}=\frac k{\bar x^2}.
\]
If the \(x_i\)'s coincide, the only positive solution is
\(x_i=1\), giving zero. Otherwise there are two distinct
roots \(a<b\) with
\[
 (a-e)(b-e)=\gamma e^2,\qquad
 k=\bar x^2/(a+b+\alpha).
\]
Put \(a=e(1+t)\) and \(b=e(1+\gamma/t)\).
Since \(\bar x\ge(2a+b)/3\), a necessary condition is
\begin{equation}\label{eq:t}
 \frac{k}{e}\ge
 \frac{(3+2t+\gamma/t)^2}{9(\gamma+1+t+\gamma/t)}.
\end{equation}

Now take \(\gamma=2\). Write \(q=3+2t+2/t\ge7\).
The right side of \eqref{eq:t} is \(q^2/(9(q-t))>4/5\).
Indeed for \(t<1/5\) we have \(q>13\), while for
\(t\ge1/5\),
\(q(q-36/5)+(36/5)t\ge-7/5+36/25>0\).
On the other hand \(r\) increases with \(\rho\) since
\(\rho=r/(\gamma-\beta r^2)\).
At \(\rho=1/2\) we have \(r=\sqrt3-1\), giving
\(k/e=1/2+\sqrt3/6<4/5\). The ratio \(k/e\) only decreases
at smaller positive \(\rho\). Thus distinct roots are impossible,
and \eqref{eq:scalar} is nonnegative. The reference is
feasible. The numerical interval follows from
\eqref{eq:base} with outward-rounded square roots.
\end{proof}

\subsection{Using magnitudes as well as signs}\label{sec:clocks}

We now construct an explicit non-Gaussian law for the
three singleton cuts. Each complementary terminal sees two
clocks, and the first visible clock determines which random
sign it uses. The clock rates and the conditional sign
probabilities depend on locally available magnitudes.
Take \(\gamma=2,\ \rho=1/2\), and use a new independent
reference \(P_s\) with all six variances \(s=8/7\).
This \(s\) is a design choice. It differs from the variance
of the optimal independent Gaussian reference.
In the rule below, measure magnitudes in units of the
\emph{tilted} standard deviation \(\sqrt{v_s}\), computed
in \eqref{eq:tiltvar}.

\begin{theorem}\label{th:clocks}
There is a law \(P_*\in\cL\) with
\begin{gather*}
  1.80713259097447<\mathcal J(P_*)<1.80713259097448,\\
  \frac{\mathcal J(P_*)}{\min_{P\in\cL_{\rm G}}\mathcal J(P)}
                         <0.879666 .
\end{gather*}
In particular, allowing general local laws reduces the
optimal Gaussian power integral by more than \(12.03\%\).
\end{theorem}

\subsection{The rule}
Generate the three independent signs \(\xi_i\) for \(U_i\)
and the six independent magnitudes of \(N(0,s)\) draws.
Write \(u_i=|U_i|/\sqrt{v_s}\) and \(v_i=|V_i|/\sqrt{v_s}\).
The following table specifies three functions. Upper interval
endpoints are excluded.
\[
\begin{array}{c|cccc}
 & [0,1/4)&[1/4,11/20)&[11/20,19/20)&[19/20,\infty)\\
 \midrule
 a&1/4&3/4&1&1\\
 b&1/6&1/2&7/8&1\\
 w&6&6&4&1
\end{array}
\]
Source \(i\) draws an independent fair sign \(Z_i\) and,
given \(u_i\), an exponential clock of rate \(w(u_i)\).
Each \(V_i\) sees two clocks. If source \(k\) has the earlier
visible clock and \(j\) is the other visible source, use
\begin{align*}
 \operatorname{sgn}(V_i)&=\xi_j\xi_k Z_k E_i,\\
 \E[E_i\mid\text{magnitudes, clocks}]&=a(u_j)b(v_i).
\end{align*}
Here \(E_i\) is a fresh sign drawn with this mean, using
independent private randomness on an allowed source.
All randomness used for \(v_i,E_i\) can be supplied in
advance at a fixed source other than \(i\), independently
of the clock variables and singleton outputs.
Each endpoint needs just the two clocks it observes.

Define \(\sigma_i=\operatorname{sgn}(U_i V_i)\), \(t_i=\sigma_i a(u_i)b(v_i)\) and \(w_i=w(u_i)\).
The resulting density is
\begin{equation}\label{eq:clocks}
 \frac{\dd P_*}{\dd P_s}
   =1+\frac{w_1t_2t_3+w_2t_1t_3+w_3t_1t_2}{w_1+w_2+w_3}.
\end{equation}
Indeed, conditional on the magnitudes, the probability that
clock \(k\) is first equals \(w_k/\sum_i w_i\) by integrating
its exponential density against the other survival probabilities.
In that event the other two outputs share its fair sign.
Their two independent mean factors multiply to
\(a(u_i)b(v_i)a(u_j)b(v_j)\). The remaining output uses
a different independent fair sign. Conditional on the
singleton signs, these are exactly the pair moments of the
density in \eqref{eq:clocks}, with zero single and triple
moments.

\subsection{A finite integral with explicit error control}
For the new reference, the one-pair power integral and
the correlation of the unit-variance rescaling of the tilt
are, respectively,
\[
  C(s)=\frac{s^2}{\sqrt{(2s-3/4)^2-s^2}},\qquad
  r_s=\frac{s}{2s-3/4}=\frac{32}{43}.
\]
The unscaled tilt variances require attention here.
For the target with unit variances and the reference with
variance \(s\), its pair precision has diagonal
\(A_s=2/(1-\rho^2)-1/s\) and off-diagonal
\(-2\rho/(1-\rho^2)\). Its marginal variance is
\begin{equation}\label{eq:tiltvar}
         v_s=\frac{1}{A_s(1-r_s^2)}
         =\frac{344}{275}\ne s .
\end{equation}
The inverse of the density in \eqref{eq:clocks} must be
averaged under this tilt. Thus the normalized magnitudes in
the table are those of standard normal variables under the
integration law, with the preceding rescaling already
included. The table does not change the magnitudes sampled
under \(P_s\).

\begin{proof}
There are \(4\cdot4\cdot2=32\) states in one pair,
indexed by the two intervals and the sign product.
Write \(p_\ell\) for their probabilities under one tilted
pair and \(w_\ell,t_\ell\) for the corresponding values
in the rule. Put \(W_{\ell mn}=w_\ell+w_m+w_n\) and
\(T_{\ell mn}=w_\ell t_m t_n+w_m t_\ell t_n+w_n t_\ell t_m\).
By independence of the tilted pairs,
\begin{equation}\label{eq:sum32}
 \mathcal J(P_*)=C(s)^3
 \sum_{\ell,m,n=1}^{32}
 \frac{p_\ell p_m p_n W_{\ell mn}}{W_{\ell mn}+T_{\ell mn}} .
\end{equation}
The smallest density in \eqref{eq:clocks} over these
states is \(2/9\). Both this check and the sum admit
direct rational enclosures.

For the bin probabilities write \(F_q(x,y)=
\Pr(X>x,Y>y)\) for standard normal variables of correlation
\(q\). A state with sign product \(z=\pm1\) has twice the
rectangle probability obtained by differencing \(F_{z r_s}\)
at the interval endpoints. Let \(\phi\) be the standard normal
density, \(\bar\Phi\) its upper tail and \(H_j\) the monic
Hermite polynomials defined by
\(\phi H_j=(-1)^j\phi^{(j)}\). For finite endpoints,
\begin{align*}
 F_q(x,y)&=\bar\Phi(x)\bar\Phi(y)+R_{160}\\
   &\quad+\phi(x)\phi(y)\sum_{h=1}^{160}
        \frac{q^h H_{h-1}(x)H_{h-1}(y)}{h!},\\
 |R_{160}|&\le\frac{|q|^{161}}{1-|q|}.
\end{align*}
For clarity we use the bivariate form of the differentiation
identity of Plackett \cite{Plackett}. Differentiating the bivariate density with respect
to \(q\) gives its mixed spatial derivative. Integration
gives \(\partial_q F_q(x,y)=\phi_q(x,y)\), the density
at the corner. The explicit Gaussian formula for this
density is analytic for \(|q|<1\), and repeated use of the
same derivative identity at zero gives the coefficients.
Integration by parts gives
\(\phi(x)H_{h-1}(x)=\int_x^\infty H_h\phi\) and
\(\int_{\mathbb R}H_h^2\phi=h!\).
Cauchy--Schwarz therefore bounds each coefficient of
\(q^h\) by one. Infinite endpoints have zero upper tail.

The accompanying rational calculation uses the three
finite positive endpoints below one and zero. It bounds
\(\phi,\bar\Phi\) there by the alternating series of
\(\exp(-x^2/2)\) through degree 62 and its integral,
with the first omitted terms as error bounds.
The interval calculation in \code{priority} rounds each
state probability outwards to
multiples of \(10^{-18}\) before summing \eqref{eq:sum32}.
All \(32^3\) ordered triples are counted, grouping
permutations exactly. The enclosures are
\[
\begin{array}{c|cc}
 &\text{lower}&\text{upper}\\\midrule
 \mathcal J(P_s)&2.06416710645281&2.06416710645282\\
 \text{equal rates}&1.84467331817808&1.84467331817809\\
 \text{table rates}&1.80713259097447&1.80713259097448
\end{array}
\]
The middle row holds both amplitude functions fixed and
sets every rate to one. Division by the certified Gaussian
minimum proves the comparison.
\end{proof}

\subsection{A lower certificate for general laws}\label{sec:lower}

A single pair gives the lower bound \(C_2\), about \(1.27123\)
at correlation one half. We can use all three product
restrictions simultaneously by allocating a fraction of
the squared likelihood ratio to each pair according to
the observed values.

\begin{lemma}\label{lem:allocate}
Let \(1<\gamma<\infty\) and \(G\ll P\). For measurable
weights \(h_i\ge0\) with \(\sum_i h_i^\gamma\le1\), write
\(G_i,P_i\) for the corresponding pair marginals and
\(H_i\) for the projection of the finite measure \(h_i G\)
onto pair \(i\). Then
\begin{align*}
   \mathcal J(P)&\ge\sum_i
     \int\left(\frac{\dd H_i}{\dd P_i}\right)^\gamma\dd P_i,\\
   \dd H_i&=\E_G[h_i\mid U_i,V_i]\,\dd G_i .
\end{align*}
\end{lemma}

\begin{proof}
Under \(P\), condition \(h_i\,\dd G/\dd P\) on pair \(i\).
The result is \(\dd H_i/\dd P_i\). Apply conditional Jensen
and sum. This includes competitors with singular components.
\end{proof}

\begin{proposition}\label{prop:generalLower}
For \(\rho=1/2,\ \gamma=2\), the unrestricted infimum
is strictly greater than \(1.42688\).
\end{proposition}

\begin{proof}
In original unit-variance target coordinates put
\(X_+=(U+V)/\sqrt3\), \(X_-=U-V\) within each pair.
Under \(G_i\) these are independent standard normals.
Bin the first absolute value at multiples of \(3/4\) up
to \(9/4\). Bin the second at multiples of \(1/4\) up to
\(3/2\), with one additional cut at \(2\).
Order both sets of bins by increasing magnitude. Assign the positive weight \(z_a\) to state \(a\)
from the corresponding row and column of
\[
 \begin{pmatrix}
 2135&1954&1646&1288&945&653&369&112\\
 2425&2212&1854&1441&1051&723&407&123\\
 3176&2877&2379&1821&1307&889&495&149\\
 5617&5007&4015&2949&2031&1334&723&214
 \end{pmatrix}.
\]
For three states \(a,b,c\), take \(h_1=z_a/
\sqrt{z_a^2+z_b^2+z_c^2}\), and use the two other
numerators for \(h_2,h_3\). If \(g_a\) is the target
one-pair bin probability, the conditional mean weight
at state \(a\) is
\[
     m_a=\sum_{b,c} g_b g_c
                  \frac{z_a}{\sqrt{z_a^2+z_b^2+z_c^2}} .
\]
Thus the projected measures of Lemma~\ref{lem:allocate}
have density \(m_a\) against their target pair laws.

Take the auxiliary pair law \(Q\) to be centered Gaussian
with marginal variances \(s'=5/4\) and correlation \(r'=7/8\).
Its two transformed variances are \(25/16\) and \(5/16\),
again with independent transformed coordinates. Write \(q_a\)
for its bin probabilities and \(q,q_1,q_2\) for its joint
and marginal densities. Let \(g\) denote the target pair
density. Every \(P_i\) is a product by complementary inputs.
Using the logarithm of the integral in the lemma and Jensen
under \(Q\), the logarithm of each summand is at least
\(2\sum_a q_a\ln m_a+\E_Q\ln(g^2/(q q_1 q_2))\), where
\begin{align*}
 \E_Q\ln\frac{g^2}{q q_1 q_2}
   &= \ln\frac{(s')^2\sqrt{1-(r')^2}}{1-\rho^2}
                   +2-\frac{2s'(1-\rho r')}{1-\rho^2}\\
   &= \ln\frac{25\sqrt{15}}{96}+\frac18 .
\end{align*}
In the inequality we discarded the two nonnegative marginal
relative entropies from \(Q\) to the corresponding factors
of \(P_i\). The same calculation uses their absolutely
continuous parts if necessary. Infinite summands already
give the desired bound.

Write \(B\) for the resulting three-term lower bound.
The program gives
\[
        2.46873<10^6\ln(B/1.42688)<2.46874 .
\]
Here \code{lower} bounds each bin probability by integrating
the first 96 terms for \(\exp(-x^2/2)\), with the integrated
Taylor remainder bounded in absolute value by
\(x^{193}/(2^{96}96!\,193)\) before normalizing.
Square roots are bracketed by integer squares. After reduction
to \(1\le y\le2\), the logarithm uses
\(t=(y-1)/(y+1)\) and \(2\sum_{j=0}^{38} t^{2j+1}/(2j+1)\)
with error at most \(3/3^{79}\).
The finite table is a chosen certificate. Its optimality
is immaterial.
\end{proof}

\section{Discussion}
Pooling permits fractional batch counts. Splitting a single
record permits a finer allocation and explains why a Gaussian
loss can persist. At equal precisions on the complete list,
retaining directions becomes worthwhile above order \(1/m\).
The final Gaussian batch becomes worthwhile at \(1/(s+1)\),
leaving the unrestricted leading coefficient unchanged.

At fixed correlations the local tests can detect a strict
loss even if a leading coefficient alone cannot decide the
question. In the three-source example at order two we have
\[
   1.42688<\inf_{P\in\cL}\mathcal J_2(P)<1.807133 .
\]
The exact infimum remains open. A second open question is
how far the finite-order proof for three active singleton
cuts extends when every source is an active singleton.
For lists with unequal fractional bounds, the leading rate
is characterized by \eqref{eq:chi}. We do not know whether
some network admits a common-function construction that
improves strictly on the fractional incidence-rank bound.

\section*{Acknowledgment}
OpenAI Codex was used throughout all sections of this
article, including the mathematical derivations, proofs,
examples, literature search, text, figure and supplemental
code. It was also used to run the computational checks.
The supplement includes an offline verification script.
It tests the partition formula and determinant expansion,
the cofactor sign criterion and the maximum-divergence
identities. It also checks the local clock rule and the
two numerical bounds at order two. The finite checks
complement the analytical proofs.

\end{document}